\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9.15in,centering]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{24,65,103}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\hypersetup{
 pdftitle={Squarefree Level of Distribution 3/20 for Fouvry\textendash Iwaniec Primes and Squarefree P5 Representations of Large Even Integers},
 pdfauthor={Haozun Huang},
 pdfsubject={Analytic number theory. MSC 2020 11N13, 11N36, 11P32, 11N32, 11R44. Version 1.1.0},
 pdfkeywords={Fouvry-Iwaniec primes, Bombieri-Vinogradov theorem, squarefree moduli, Gaussian primes, squarefree P5, almost primes, Richert weights, level of distribution, Goldbach problem}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\ord}{ord}
\newcommand{\eps}{\varepsilon}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\FI}{\mathcal P_{\mathrm{FI}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\sS}{\mathfrak S}
\newcommand{\llog}{\ll_{\log}}
\newcommand{\ol}[1]{\overline{#1}}
\newcommand{\vphi}{\varphi}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\abs}[1]{\lvert#1\rvert}

\newcommand{\res}[1]{\,(\mathrm{mod}\,#1)}
\newcommand{\keywords}[1]{\par\noindent{\small\textit{Keywords.} #1\par}}
\newcommand{\EE}{\mathcal E}
\newcommand{\Lcal}{\mathcal L}
\newcommand{\sqsum}{\sideset{}{^{\flat}}\sum}
\newcommand{\qq}{\mathcal Q}
\newcommand{\Vh}{V_c}

\newcommand{\Klin}{\mathcal K}
\newcommand{\bld}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\subjclass}[2][2020]{\par\noindent{\small\textit{#1 Mathematics Subject Classification.} #2\par}}
\newcommand{\Bsmall}{\mathsf{B}_{1/50}}
\newcommand{\Hi}{\mathsf{H}_{i}}
\newcommand{\cB}{\mathfrak B}
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}%
 \setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}%
 \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
 \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 1pt}}
\title{\Large\bfseries Squarefree Level of Distribution \(3/20\) for\\
 Fouvry--Iwaniec Primes and Squarefree \(P_5\)\\
 Representations of Large Even Integers}
\author{Haozun Huang\\[-1pt]
 \small\href{https://orcid.org/0009-0001-3656-0400}{ORCID 0009-0001-3656-0400}}
\date{\small 23 December 2026 \quad $\cdot$ \quad Version 1.1.0}
\begin{document}
\maketitle
\begin{abstract}
For Fouvry--Iwaniec primes \(p=u^2+k^2\) with \(u\) prime, we obtain a
Bombieri--Vinogradov estimate at every level \(\theta<3/20\) over odd
squarefree moduli with a common residue. We use the unweighted
estimate of OurGoldbachProofs, Theorem~A, at level \(1/50\).
With the critical-line assertion for finite-order Hecke characters
of \(\Q(i)\), every sufficiently large even \(X\) has a representation
\(X=p+n\) with \(n>1\) squarefree and at most five prime factors,
each at least \(X^{2353/100000}\).
For each fixed nonzero even \(a\), the same factor conditions
hold for \(n=p+a\) with \(p\le X\).
We compare two congruences on each Gaussian line, using interpolation
on short segments to control resonant directions. A weighted sieve
then gives the five-factor bound. For this family of weights the
critical level lies strictly between \(0.14970\) and \(0.14971\).
\end{abstract}


\section{Introduction}\label{sec:intro}

A prime coordinate on a Gaussian integer becomes a linear condition
after factorization. We choose one factor to set the direction of a
line, then compare two norm congruences along that line. This lets us
recover the main term from small moduli even when neither of the
two factors has useful cancellation near rational frequencies.

\subsection{External inputs and conventions}\label{sec:input}

Let \(\FI\) be the set of rational primes \(p=u^2+k^2\) with \(u>0\)
prime and \(k>0\) integral. Count each \(p\) once. Write
\(\chi=\chi_{-4}\), let \(l\) denote a rational prime, and put
\begin{align*}
 \Psi&=\prod_l\left(1-\frac{\chi(l)}{l-1}\right),\\
 M(x)&=\frac{\Psi}{2}
 \iint_{\substack{u\ge2,\ v\in\R\\3\le u^2+v^2\le x}}
 \frac{\dd u\dd v}{\log u\log(u^2+v^2)}
 \ \sim\ \frac{\pi\Psi}{2}\frac{x}{(\log x)^2}.
\end{align*}
The product is taken in increasing prime order. For an integer \(c\)
define a multiplicative function on odd squarefree integers by
\(h_c(1)=1\), \(h_c(l)=0\) if \(l\mid c\), and otherwise
\begin{equation}\label{eq:hl}
 h_c(l)=\frac{l-1-\chi(l)-(\frac cl)}
                  {(l-1)(l-1-\chi(l))}.
\end{equation}
Here \((\frac cl)\) is the Legendre symbol. A superscript \(\flat\)
restricts a sum to odd squarefree integers. Set
\[
 \pi_{\rm FI}(y;q,c)=\#\{p\in\FI:p\le y,\ p\equiv c\pmod q\}.
\]

For the divisor function \(\tau\) and \(C\ge0\) write
\[
 \cB(x;\theta,C)=\sup_{c\in\Z}\ \sqsum_{q\le x^\theta}\tau(q)^C
 \sup_{0\le y\le x}
 \bigl|\pi_{\rm FI}(y;q,c)-h_c(q)M(y)\bigr|.
\]
One residue \(c\) serves all moduli. The endpoint may depend on \(q\).
We use the following two inputs.

\bld{\(\Bsmall\)}
For all fixed \(J,C>0\), \(\cB(x;1/50,C)\ll_{J,C}x(\log x)^{-J}\).
This is a restriction of the unweighted count in OurGoldbachProofs
\cite[Theorem~A]{OGP}, including its analytic inputs. Their
normalization gives \(M=\Psi M_0\) and \(h_c(q)=H(q,c)/\Psi\).

\bld{\(\Hi\)}
All nontrivial zeros of finite-order Hecke \(L\)-functions over
\(\Q(i)\) lie on the critical line. This is the case of
\cite[Theorem~1.1 and Corollary~1.2]{OAI} used for the upper sieve.
It also follows from the Dedekind zeta assertion of Alp\"oge,
Anonymous and Claude \cite{AAC} for the relevant ray class fields,
by abelian factorization and holomorphy of the nonprincipal factors.

\subsection{Results}

\begin{theorem}[Squarefree level of distribution]\label{thm:bv}
Assume \(\Bsmall\). For \(0<\theta<3/20\) and fixed \(J,C>0\),
\begin{equation}\label{eq:bv}
                 \cB(x;\theta,C)\ll_{\theta,J,C} x(\log x)^{-J}.
\end{equation}
The sum includes prime moduli and arbitrary products of distinct odd primes.
\end{theorem}

For even \(c\ne0\) extend \(h_c\) by \(h_c(2)=0\) and set
\begin{equation}\label{eq:sing}
 \sS(c)=\prod_l\frac{1-h_c(l)}{1-1/l}.
\end{equation}
The product is bounded below by a positive absolute constant.
Indeed \(h_c(l)=1/l+O(l^{-2})\) away from \(2c\), all local factors
are positive, and primes dividing \(c\) can only increase the product
relative to the worst choice of unit class. Let \(\Omega(n)\) count
prime factors with multiplicity and \(P^-(n)\) be the least prime
divisor of \(n>1\). We call \(n\) a \(P_k\) if \(\Omega(n)\le k\).

\begin{theorem}[Large even integers]\label{thm:even}
Assume \(\Bsmall\) and \(\Hi\). For every sufficiently
large even \(X\) there are at least
\begin{equation}\label{eq:result}
 0.022\,\sS(X)\frac{M(X)}{\log X}
\end{equation}
distinct \(p\in\FI\) for which \(n=X-p>1\) is squarefree,
\(\Omega(n)\le5\), and \(P^-(n)\ge X^{2353/100000}\).
\end{theorem}

\begin{corollary}[Fixed shifts]\label{cor:shift}
Assume \(\Bsmall\) and \(\Hi\). Fix a nonzero even integer \(a\). For all
sufficiently large \(X\), at least
\(0.022\,\sS(-a)M(X)/\log X\) distinct \(p\in\FI\), \(p\le X\),
have \(p+a>1\) squarefree with at most five prime factors, all at
least \(X^{2353/100000}\).
\end{corollary}

To describe the cost of reducing the number of factors, let
\(\Klin=2e^\gamma\), with \(\gamma\) Euler's constant. The linear sieve
functions \(F,f\) are specified by
\[
 J_0(s)=sF(s)/\Klin,\qquad j_0(s)=sf(s)/\Klin.
\]
Here \(J_0=1\) up to 3 and \(j_0=0\) up to 2. Beyond these ranges
\(J_0'(s)=j_0(s-1)/(s-1)\) and
\(j_0'(s)=J_0(s-1)/(s-1)\), respectively. For \(0<D<1\) and \(0<Z<D/2\) put
\(b=1/2-2Z\) and define
\begin{align}
 H_{D,Z}(t)&=\min\{F((D-t)/Z),\ (b-t)^{-1}\},\label{eq:cost}\\
 \mathcal R(D,Z,Y_0)&=\frac1{Y_0}+
 \frac1{f(D/Z)}\int_Z^{Y_0}
        \left(\frac1t-\frac1{Y_0}\right)H_{D,Z}(t)\dd t .\label{eq:R}
\end{align}
All terminating decimals denote exact rational numbers.
An entry of the minimum is \(+\infty\) when its denominator or sieve
argument is nonpositive. For \(k=3,4,5\) let \(D_k\) be the infimum of
\(D\in(0,1)\) for which \(\mathcal R<k+1\) at some \(Z,Y_0\) as above,
with \(\max(Z,1/(k+1))<Y_0<\max(D,b)\).

\begin{theorem}[Continuous single-marker thresholds]\label{thm:crit}
For the cost in \eqref{eq:cost}--\eqref{eq:R},
\[
 \begin{aligned}
 .14970 &<D_5<.14971,\\
 .23846 &<D_4<.23847,\\
 .353214&<D_3<.35322 .
 \end{aligned}
\]
\end{theorem}

At a marked prime of size \(X^t\) the two costs are the linear
sieve with residual exponent \(D-t\) and an upper sieve on Gaussian
generators. Even with the cheaper choice at every \(t\), the
four-factor threshold for this cost exceeds \(3/20\).

\subsection{Relation to recent work}

Fouvry and Iwaniec \cite{FI} proved the prime asymptotic.
Grimmelt \cite[Theorem~1.3 and Corollary~1.4]{Gr} treated
progressions to logarithmic moduli. OurGoldbachProofs \cite{OGP}
prove two distribution estimates with different quantifiers.
Their Theorem~A allows all moduli and a separate maximum over
residues at every level below \(1/8\). Their Theorem~B reaches
levels below \(3/22\) for a common residue on moduli admitting a
prescribed factorization. Theorem~\ref{thm:bv} keeps the common
residue and covers every odd squarefree modulus up to \(x^\theta\),
including primes, for each \(\theta<3/20\).

Corollary~2 of \cite{OGP} treats \(X-p\) and \(p+a\) with six
factors and roughness \(X^{1/56}\). The even-integer case has a
separate formal development \cite{P6}. We use their averaging on
lines, completion on a conic and root spacing
\cite[Sections~3, 4 and 6]{OGP}. The additional distribution
enters both the lower sieve and the first part of the marked-prime
integral. The second part retains the upper sieve on Gaussian
prime generators.

\bld{Version note}
Theorems~\ref{thm:bv}, \ref{thm:even} and \ref{thm:crit} and
Corollary~\ref{cor:shift} retain the numbers and conclusions of the
\href{https://doi.org/10.5281/zenodo.25529625}{original preprint}.
The notation \(\Bsmall,\Hi\) makes its two inputs explicit. In particular
the maximum over the residue in Theorem~\ref{thm:bv} remains
outside the modulus sum.

\subsection{Proof architecture}\label{sec:method}

\bld{Recovering the main term}
Write \(q=rs\), with \(r\) supported on primes below a logarithmic
cutoff. Outside a set of small harmonic mass \(r\le X^{.01}\).
For a block \(S_q\) of norms in the class \(c\) we estimate
\(S_q-S_r/s\) before evaluating either term.
Proposition~\ref{prop:comp} then lets us reassemble the divisor
convolutions at \(r\) and apply \(\Bsmall\) just once.
The root-spacing bound \eqref{eq:offzero} costs
\(\sqrt{Xd}\,Q^{3/2}\) up to \(X^\eps\). At \(Q=X^{3/20}\) this
requires a divisor exponent below \(.55\). A free factor exceeding
\(X^{.451}\) leaves \(d\le2X^{.549}\). Otherwise
Lemma~\ref{lem:choice} supplies a direction with
squared length between \(X^{.01}\) and \(X^{.348}\). The upper endpoint leaves a saving
of \(.002\) when the lifting errors are summed in Section~\ref{sec:low}.

\bld{Which frequencies survive}
The large coefficient in the Gaussian product may have substantial
mass near low-order rationals. Lemma~\ref{lem:project} removes these
discs and bounds the mass that returns when we restore compact
support. For the complementary frequencies the differences on a
conic give the required rank bound in Section~\ref{sec:medium}.
For shorter directions, Lemma~\ref{lem:line} extends a rational
relation from a dense segment. Lemma~\ref{lem:common} uses five
families of lines to obtain a common centre. The overlap of its
images under multiplication by \(q\) is charged in
Section~\ref{sec:short}.

\bld{Lifting and sieving}
On the removed discs we fix one Fourier component before summing
over moduli. Lemma~\ref{lem:lift} counts the lifts at \(s\), leaving
ordinary primes of size \(\sqrt X\) in progressions. After
Theorem~\ref{thm:bv} is assembled, Proposition~\ref{prop:mark}
uses \(\Hi\) to bound the cost of large marked primes. The count
in Section~\ref{sec:five} uses one fixed switch. The continuous
optimization in Section~\ref{sec:cert} is independent of this count.

\section{A comparison of two moduli}\label{sec:compare}

The notation below applies throughout the comparison and the sieve.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
\(L=\log X,\ Y=\sqrt X\) & logarithmic and coordinate scales\\
\(q\le Q\le X^{3/20},\ R<q\le2R\) & modulus, upper limit and dyadic block\\
\(q=rs,\ P=L^\kappa\) & factors supported on primes \(\le P\) and \(>P\)\\
\(A,B,\ K=A/(BR)\) & lengths of \(z,v\) and scale along a line\\
\(D,Z,Y_0,W\) & sieve level, roughness, marker limit and switch exponents\\
\bottomrule
\end{tabular}
\end{center}
We use \(\llog\) to allow a fixed power of \(L\). The power may depend on fixed
smoothness bounds and on the desired saving. All appearances of
\(X^{o(1)}\) multiplying an error with a power saving are uniform for
the displayed ranges. For a vector \(z=(z_1,z_2)\) write
\(Nz=z_1^2+z_2^2\), identifying the plane with \(\Z[i]\) on lattice
points. Write \(e(t)=\exp(2\pi i t)\).

For an odd squarefree modulus and a unit \(c\) let
\[
 \rho_l(q)=\#\{j\bmod q:j^2\equiv c-l^2\pmod q\},
\]
where in this notation the subscript may be any integer. The unit
circle count gives, for an odd prime \(p\nmid c\),
\begin{equation}\label{eq:circle}
 \sum_{l\bmod p}\rho_l(p)=p-\chi(p),\qquad
 \sum_{l\bmod p}^{*}\rho_l(p)=p-\chi(p)-1-(\tfrac cp).
\end{equation}
Indeed \(\sum_l(\frac{l^2-c}{p})=-1\), by counting the factorizations
of \(c\) as a difference of two squares. The star denotes units.
Consequently \(\sum_{l\bmod q}\rho_l(q)\llog q\), and the unit
average \(\bar\rho(q)\) is \(\llog1\). For any unit class the same
bounds hold for the number of points of prescribed norm.

\subsection{The comparison sum}

Fix an interval \(I\subset(X,2X]\). For \(n=\ell^2+m^2\) consider
\begin{equation}\label{eq:Sq}
 S_q=\sum_{\substack{\ell>0,\ m\in\Z\\ n\in I,\ n\equiv c\res q}}
       \one_{\ell\ {\rm prime}}\frac{\Lambda(n)}{\log n}.
\end{equation}
Take \(P=L^\kappa\) for a large fixed \(\kappa\).
Write \(q=rs\) with \(r\) the product of its prime divisors at most
\(P\). Unless otherwise specified, \(\qq\) consists of the odd
squarefree \(q\le Q\) with \((q,c)=1,\ r\le X^{.01}\). The factors
\(r,s\) are allowed to equal 1. The division depends only on \(q\).
For \(s\) so obtained,
\begin{equation}\label{eq:roughmeans}
  \bar\rho(s)=1+O(L/P),\qquad sh_c(s)=1+O(L/P).
\end{equation}
Each local factor differs from 1 by \(O(1/p)\), and
\(\omega(s)\ll L\).

\begin{proposition}[Comparison of norm classes]\label{prop:comp}
Given \(J>0\), if \(\kappa\) is sufficiently large in terms of \(J\), then
\[
       \sum_{q\in\qq}|S_q-S_r/s|\ll_J XL^{-J}.
\]
The estimate is uniform in \(c,I,Q\).
\end{proposition}

With \(\nu=1/(2\kappa)\), Rankin's
inequality gives
\begin{align*}
 \sqsum_{\substack{q\le Q\\r>X^{.01}}}\frac1q
 &\ll L X^{-.01\nu}\prod_{p\le P}(1-p^{-1+\nu})^{-1}\\
 &\ll L X^{-.01\nu}\exp(O_\kappa(\sqrt L)).
\end{align*}
In the last step it suffices to sum over integers up to \(P\).
For the unweighted prime count we may therefore discard these moduli
by the bound \(2X/q+1\), and likewise for the main term by
\(h_c(q)\llog1/q\).

The outer proper prime powers in \eqref{eq:Sq} cost
\(O(X^{1/2+o(1)})\) per modulus, since the number of representations
is at most \(4\tau(n)\). Each odd prime represented as a sum of two
squares has a unique unordered pair of positive coordinates. Exactly
one is odd. The cases with a coordinate 2 cost \(O(Y)\) per modulus,
so that, up to these errors, division by 2 gives the number \(T_q\)
of distinct primes in the interval. They remain negligible on both
sides of the comparison. If \(\Delta M\) is the increment of \(M\)
over \(I\), multiplicativity gives
\begin{align}
 T_q-h_c(q)\Delta M
  ={}&T_q-T_r/s+s^{-1}(T_r-h_c(r)\Delta M)\notag\\
     &+h_c(r)(1/s-h_c(s))\Delta M. \label{eq:putback}
\end{align}
The middle difference costs at most a harmonic sum over \(s\)
times the small-modulus input, with arbitrary logarithmic saving.
Equation~\eqref{eq:roughmeans} bounds the last line by
\(O_{\log}(X/(qP))\). For a nonunit class a prime counted must
divide \(q\), hence there are at most \(\omega(q)\) possibilities.

To recover \(\tau(q)^C\), sum trivially for \(\tau(q)>L^U\), using
\(\sum_{q\le Q}\tau(q)^{C+1}/q\llog1\), and increase the saving for
the other moduli. This argument for the true count is made after
\eqref{eq:putback}. Finally discard \(y\le x(\log x)^{-M_1}\) by
the elementary progression bound, including the analogous bound for
\(M(y)h_c(q)\). Split the rest into dyadic blocks. On each, use a common
mesh of spacing \(XL^{-M_2}\). The sum of the endpoint estimates bounds
the sum of the maxima on the mesh. Monotonicity between consecutive
endpoints costs at most \(O(h_c(q)XL^{-M_2})\) in addition, by the
integral for \(M\). Choose \(M_1,M_2\) before the endpoint precision.
Since \(\theta<3/20\), every retained block satisfies
\(x^\theta\le X^{3/20}\).

\subsection{Removing boundaries and large coefficients}\label{sec:remove}

For a subset of moduli let \(D(n)=\sum_q\one_{n\equiv c\res q}\).
The Chinese remainder theorem gives
\begin{equation}\label{eq:progression-moment}
 \sum_{n\le2X}D(n)^2\ll X\sum_{q,q'\le Q}\frac1{[q,q']}+Q^2
 \ll XL^3+Q^2 .
\end{equation}
The last inequality follows on expanding
\((q,q')=\sum_{d\mid(q,q')}\vphi(d)\).
For fixed \(k\), \(\sum_{n\le2X}\tau(n)^k\llog X\) by comparison
with an ordinary divisor convolution of fixed order. Two applications
of Cauchy's inequality give, for a set \(\mathcal B\subset[1,2X]\),
\[
 \sum_{n\in\mathcal B}D(n)\tau(n)^k
 \llog \sqrt{X\sum_{n\in\mathcal B}D(n)} .
\]
Thus a strip in \(n\) of width \(\delta X\) costs
\(O_{\log}(\sqrt{X(\delta X+Q)})\). Also, for \(0\le b(n)\le4\tau(n)\),
\[
 \sum_n D(n)b(n)\tau(n)^k\llog
        \sqrt{X\sum_n D(n)b(n)}
\]
by the same inequalities, with one copy of \(b(n)\) in the second
moment absorbed by a divisor power. For the small-modulus side
collect identical \(r\)'s first, paying at most \(O(L)\).

Remove \(\ell<YL^{-H}\), with \(H\) a sufficiently large constant.
Covering the strip by complete residue boxes of side \(q\) and using
\eqref{eq:circle} gives \(\sum D(n)b(n)\llog XL^{-H}\) for its
representation multiplicities. Henceforth
\(\lambda(\ell)\) denotes the indicator of primes in
\([YL^{-H},2Y]\). Nonprimitive products have \(\ell\mid m\) and
there are \(O(YL^H)\) such pairs. Even with divisor weights their total
cost over the moduli is at most \(X^{.65+o(1)}\).
A factor \(\tau(d)^k\), \(d\mid n\), can be cut at any sufficiently
large power of \(L\) with arbitrary logarithmic saving by
\eqref{eq:progression-moment} and higher divisor moments. All these operations precede
the choice of a spectral cutoff.

\section{Choosing a Gaussian factor}\label{sec:hb}

Let \(M_1'=\mu\one_{d\le(2X)^{1/4}}\), let \({\bf u}\) be the
constant arithmetic function 1 and let \(\delta_1\) be the convolution
identity. The fourth power under convolution of
\(\delta_1-M_1'*{\bf u}\) vanishes up to \(2X\). Convolving with
\(\Lambda\) gives the fourth-order identity of Heath--Brown \cite{HB},
\begin{equation}\label{eq:hb}
 \Lambda(n)=\sum_{j=1}^4(-1)^{j-1}\binom4j
  \big((M_1')^{*j}*{\bf u}^{*(j-1)}*\log\big)(n)
 \quad(n\le2X).
\end{equation}

\begin{lemma}[Choice of variable]\label{lem:choice}
The terms of \eqref{eq:hb} on \(X<n\le2X\) can be partitioned with
smooth weights on the free variables into the following two forms.
In the first, a constant or logarithmic variable is free and its
complementary product satisfies \(d\le2X^{.549}\). In the second,
a factor \(X^{.01}\le t\le X^{.348}\) is selected by a product of
one-variable conditions.
\end{lemma}
\begin{proof}
Take a smooth \(0\le w\le1\), zero up to 1 and one from 2 on. For
the constant and logarithmic variables \(t_i\) in a fixed order put
\(w_i=w(t_i/X^{.451})\). Use the partition
\[
  1=\sum_i w_i\prod_{j<i}(1-w_j)+\prod_j(1-w_j).
\]
Each summand of the first sum gives the first form. In the remaining
product all variables are at most \(X^{.452}\) for large \(X\).
If no factor is in the required range, there can be at most two
above \(X^{.348}\), since \(3\cdot.348=1.044\). With at most eight
variables their product is at most \(X^{2\cdot.452+6\cdot.01}
=X^{.964}\). This is impossible. Select the first eligible factor,
imposing ineligibility on its predecessors.
\end{proof}

For the second form group the other factors into \(b=n/t\). Cut both
variables into intervals of ratio \(1+L^{-H'}\), starting at the
relevant size cutoffs. Boundary rectangles have product in two
intervals of total length \(O(XL^{-H'})\). Count their union once by
Section~\ref{sec:remove}. The factor \(1/\log n\) may be frozen in
each interior rectangle, since the total absolute divisor sum is
\(O_{\log}(X)\). Thus \(H'\) is chosen before assigning a saving
to each of the \(O(L^{2H'+2})\) rectangles. The first form will be
handled separately in Section~\ref{sec:typeone}.

Write \(z,v\in\Z[i]\) and \(z\cdot v=\Re(z\ol v)\). For any primitive
\(\ell+im\) and \(bt=\ell^2+m^2\), exactly four factorizations
\[
               \ell+im=z\ol v,\qquad Nz=b,\quad Nv=t
\]
occur. No inert prime divides the product, only one conjugate branch
of a split prime occurs, and \(1+i\) occurs at most once. The valuations
in \(b,t\) therefore prescribe the factors up to a common unit, even if
\((b,t)>1\). In particular \(v\) is primitive. Conversely any extra
nonprimitive products counted with \(z\) unrestricted are absorbed
by the bound for \(\ell\mid m\), since their Gaussian divisor
multiplicity is \(X^{o(1)}\).

Up to a factor \(1/4\) the rectangular sum now takes the form
\begin{equation}\label{eq:Cq}
 C_q(f_1)=\sum_{v\ {\rm primitive}}\beta(v)
  \sum_{z\in\Z^2}f_1(z)\lambda(z\cdot v)
                   \one_{Nz\,Nv\equiv c\res q}.
\end{equation}
The coefficient \(f_1\) is supported on the large variable. We have \(|z|\asymp A,\ |v|\asymp B\),
\begin{equation}\label{eq:range}
 AB\asymp\sqrt X,\qquad X^{.01}/2\le B^2\le2X^{.348},\qquad
 \frac A{QB}\gg X^{.002}.
\end{equation}
Both coefficients are bounded by fixed divisor powers times powers of
\(L\), and can be truncated to \(L^{C_0}\) as in
Section~\ref{sec:remove}. They are common to the moduli. The following
comparison, with any prescribed logarithmic saving, will suffice.
\begin{proposition}[Bilinear comparison]\label{prop:bilin}
Under \eqref{eq:range}, for the coefficients in \eqref{eq:Cq} and
sufficiently large \(\kappa=\kappa(J,C_0)\),
\[
  \sum_{q\in\qq}\big|C_q(f_1)-s^{-1}C_r(f_1)\big|
      \ll_{J,C_0} A^2B^2 L^{-J}.
\]
The large variable may have arbitrary support in a fixed multiple
of the box of side \(A\) centred at the origin.
\end{proposition}

Before proceeding remove \(\tau(q)>L^{C_*}\) or
\(r_2(Nv)>L^{C_*}\), with \(r_2\) counting representations as a
sum of two squares. For fixed \(q,v\), completion of boxes in \(z\)
gives \(O_{\log}(A^2/q)\) for either term, since \(A\gg q\) and
the smaller modulus has the factor \(1/s\). The number of removed
directions is \(\llog B^2L^{-C_*}\) by a second moment of \(r_2\).
The corresponding harmonic sum over removed moduli is
\(\llog L^{-C_*}\). These estimates refer to the original coefficients.
All subsequent comparisons use the same truncated set of directions.
In particular for every positive integer \(h\) and residue \(b'\),
\begin{equation}\label{eq:directions}
 \#\{v:Nv\equiv b'\res h\}\ll L^{C_*}(1+B^2/h).
\end{equation}

\section{Removing the low frequencies}\label{sec:projection}

The order of the two cutoffs matters. We first split the spectrum
of \(f_1\), then multiply both pieces by the same spatial cutoff.
The gap between the radii indexed by \(E_0\) and \(E\) pays for
the resulting convolution in \eqref{eq:Schur}.

For a sequence \(a\) on \(\Z^2\) let
\(\widehat a(t)=\sum_z a(z)e(z\cdot t)\) on \(\T^2=(\R/\Z)^2\)
with probability measure. Write \(\|x\|_{\T}\) for distance to the
nearest integer. The order of a rational point is the least positive
integer annihilating it. Let
\[
 \EE_E=\bigcup_{\substack{u\le L^E\\ j\in(\Z/u\Z)^2}}
  \{t:|t-j/u|\le L^E/A\},\qquad
 \widehat{\mathcal P_E a}=\one_{\EE_E}\widehat a ,
\]
using the torus distance. Choose \(0\le\phi\le1\) smooth of compact
support with \(\phi_A(z)=\phi(z/A)=1\) on the support of \(f_1\).
Define
\begin{equation}\label{eq:proj}
 a_0=\phi_A\mathcal P_E f_1,\qquad
 a_1=\phi_A(1-\mathcal P_E)f_1,\qquad f_1=a_0+a_1 .
\end{equation}
The last multiplication restores the bounded length of each line
after the projection.

\begin{lemma}[Spectral leakage]\label{lem:project}
We have \(\|a_1\|_2\le\|f_1\|_2\ll AL^{C_0}\) and
\[
 \int_{\EE_E}|\widehat f_1(t)|\dd t+\|a_1\|_\infty
        \ll L^{5E/2+C_0}.
\]
For \(E>E_0+2\) and \(N>2\),
\begin{equation}\label{eq:Schur}
 \|\one_{\EE_{E_0}}\widehat a_1\|_2
 \ll_N L^{-(N-2)E}\|f_1\|_2.
\end{equation}
\end{lemma}
\begin{proof}
The area is \(O(L^{5E}/A^2)\) by summing \(u^2\) discs per
denominator. Apply Cauchy's inequality and Plancherel. For the last
bound the convolution kernel of multiplication by \(\phi_A\) satisfies
by Poisson summation
\[
 |\widehat{\phi_A}(w)|\ll_N
        A^2\sum_{k\in\Z^2}(1+A|w+k|)^{-N}.
\]
If \(t\in\EE_{E_0}\) and \(t'\notin\EE_E\), their distance is at least
\(L^E/(2A)\), using the same rational centre. Both the row and column
integrals of the absolute kernel restricted to these pairs are bounded
by a constant times \(\int_{|x|\ge L^E/2}(1+|x|)^{-N}\dd x\).
Schur's test gives \eqref{eq:Schur}.
\end{proof}

\begin{proposition}[High frequencies]\label{prop:high}
After the truncations in Section~\ref{sec:hb}, for each \(J_1\) one can
fix \(E\) in \eqref{eq:proj} so that on any subset of the moduli
\(q\asymp R,\ q\le Q\),
\[
                  \sum_q |C_q(a_1)|\ll A^2B^2L^{-J_1}.
\]
One may choose a separate unit class for each modulus. The same
estimate holds on replacing the moduli by their distinct small parts.
\end{proposition}

\subsection{A positive form on each line}

We develop the estimate for a function \(a\) supported on
\(|z|\ll A\), and later take \(a=a_1\). Write \(w=iv\),
\(K=A/(BR)\), and let \(M_{qw}\) denote multiplication by
\(\one_{Nz\,Nw\equiv c\res q}\). The mask is zero for a nonunit
\(Nw\). Group by \(\gamma=z\bmod q\) and \(\ell=z\cdot v\).
There are \(\llog q\) choices of \(\gamma\) per direction and
\(O(AB/q)\) choices of \(\ell\) per class. The integral kernel of
\(z\mapsto z\cdot v\) is generated by \(w\), and the step on a
fixed class is \(qw\), by primitivity.

Let \(p_j=\psi(j/K)/\sum_k\psi(k/K)\) for a fixed smooth nonnegative
compactly supported function positive near zero. Put
\[
 P_{qw}a(z)=\sum_jp_j a(z+jqw),\quad
 T_{qw}=M_{qw}P_{qw}^*P_{qw}M_{qw},\quad
 V(a)=\sum_{q,w}\langle a,T_{qw}a\rangle .
\]
Each mask commutes with its translations. On a line the averaging
preserves the sum and enlarges the support to at most \(O(K)\) sites.
Cauchy over the classes and lines and then on the enlarged supports
gives
\begin{equation}\label{eq:V}
 \left(\sum_q|C_q(a)|\right)^2
       \llog RAB^3 K V(a)=A^2B^2 V(a).
\end{equation}
The powers of \(L\) here depend on the original direction and
coordinate bounds, independently of \(E\).

\subsection{The cost of a group of preimages}\label{sec:group}

Write \(\tau'=qt\) on the torus. Define
\[
 a_{\gamma,q}(\tau')=q^{-2}\sum_{qt=\tau'}e(-\gamma\cdot t)\widehat a(t),
 \qquad W(x)=\Big|\sum_j p_j e(jx)\Big|^2.
\]
Direct orthogonality gives
\(\sum_\gamma |a_{\gamma,q}|^2=q^{-2}\sum_{qt=\tau'}|\widehat a(t)|^2\).
The multiplier satisfies \(W(x)\ll_N(1+K\|x\|_{\T})^{-N}\) by
finite differences. Applying Parseval on each class yields
\begin{equation}\label{eq:energy}
 V(a)=\sum_q\int_{\T^2}\sum_w W(\tau'\cdot w)
 \sum_{\substack{\gamma\bmod q\\N\gamma\,Nw\equiv c\res q}}
      |a_{\gamma,q}(\tau')|^2\dd\tau'.
\end{equation}
These identities extend by density to arbitrary spectral restrictions
in \(\ell^2\). In particular \(q^{-2}\sum_{qt=\tau'}|\widehat a(t)|^2\)
integrates to \(\|a\|_2^2\).

Normalize coefficients of this last spectral density by the reference
size \(B^2/q\). With \(W\le1\), fixing \(\gamma\) first gives the
relative bound \(qm/B^2\) if each unit norm class contains at most
\(m\) of the directions under consideration. A second bound uses the
order of a centre in the original torus.

\begin{lemma}[Preimage bound]\label{lem:pre}
Suppose \(\tau'=p/d+\epsilon'\) with a common real displacement
and \(\gcd(p_1,p_2,d)=1\). Write \(t=t_0+\epsilon'/q\),
\(qt_0=p/d\). Group the preimages according to
\(u=\ord(t_0)=dh,\ h=(q,u)\). For \(m_0\) directions the relative
coefficient within a group is
\begin{equation}\label{eq:pre}
       \llog \min\{hm_0/B^2,\ 1+h/B^2\}.
\end{equation}
Summing these bounds costs at most an additional \(\tau(q)\) for
the split by \(h\).
\end{lemma}
\begin{proof}
An original order \(u\) becomes \(u/(q,u)\) after multiplication by
\(q\). Two centres in the group differ by a point killed by \(q\)
and \(dh\), hence by \(h\). Cancelling a common exponential leaves distinct
characters modulo \(h\). The squared sum of the grouped transform
over \(\delta\bmod h\), using any lifts to \(\gamma\bmod q\), equals
\(h^2q^{-4}\sum_{\rm group}|\widehat a(t)|^2\).
Each \(\delta\) has \(O_{\log}(q/h)\) admissible lifts for a fixed
direction, by squarefreeness and \eqref{eq:circle}. Summing over
directions gives the first bound. Fixing \(\delta\) instead forces
\(Nw\equiv c/N\delta\bmod h\) when admissible. Apply
\eqref{eq:directions} to obtain the second. The split before squaring
uses Cauchy's inequality over \(h\mid q\).
\end{proof}

After the change of variables back to \(t\), the relative coefficients
may be averaged at fixed \(t\) with weights \(1/q\asymp1/R\).
We seek a saving \(L^{-J_2}\) in \(V(a_1)/(A^2B^2)\) for any prescribed
\(J_2\). The tools will be a uniform small coefficient off fixed
low-order discs, and \eqref{eq:Schur} on those discs. All choices
from finite sets of centres or directions may be made in
lexicographic order to ensure measurability.

\section{Conic resonances and differences}\label{sec:medium}

Fix \(\eta=10^{-8}\). Throughout the directional argument use dyadic
ranges \(R<q\le2R\), including 1 in the first range. We have
\begin{equation}\label{eq:power}
 \sqrt X\ge R^{10/3},\qquad A/R^2\gg X^{.025},\qquad
 K\gg X^{.002},\qquad B\gg X^{.005}.
\end{equation}
For \(B>R^{3/5}\) call \(w\) resonant if
\(\|\tau'\cdot w\|_{\T}\le Z_1/K\), with \(Z_1=L^{C_1}\).
The rest cost an arbitrarily small power of \(L^{-1}\) by
\eqref{eq:directions} and the bound on \(W\), since \(B^2\gg q\).
If no unit norm class contains at least \(B^2/(qL^{C_2})\) resonant
points, the first relative bound of Section~\ref{sec:group} suffices.
Take \(C_1,C_2\) large compared with the desired saving and fixed
losses. We examine a class meeting this threshold.

\subsection{Long directions}

Suppose \(B\ge R^{3/4}X^\eta\). For a unit \(\sigma\bmod q\) and a
frequency of order \(d\mid q\),
\begin{equation}\label{eq:Weil}
 \Big|\sum_{\substack{w\bmod q\\Nw\equiv\sigma\res q}}
 e(a\cdot w/q)\Big|\llog q/\sqrt d,\qquad d=\ord(a/q).
\end{equation}
At an odd prime with nonzero frequency, imposing the norm by additive
orthogonality and completing both squares gives
\[
 \chi(p)\sum_{b\bmod p}^{*}
       e\big((-b\sigma-Na\,\ol{4b})/p\big).
\]
Weil's bound \cite{Weil} gives \(2\sqrt p\), with absolute value 1
if \(Na=0\bmod p\). At zero frequency use \eqref{eq:circle}.
Multiplication of local frequencies by units in the Chinese remainder
theorem preserves their orders. The resulting divisor factors are
covered by the truncation on \(\tau(q)\).

Choose a smooth nonnegative compactly supported \(\Phi\) majorizing
the box and annulus of interest at unit scale. Poisson summation in
residue classes, followed by \eqref{eq:Weil}, yields
\begin{align}
 &\frac q{V^2}\Big|\sum_{Nw\equiv\sigma\res q}
   \Phi((w-b)/V)e(\xi\cdot w)\Big|\notag\\
 &\hspace{12mm}\llog \sum_{d\mid q}d^{-1/2}
     \sum_{\substack{a\in\Z^2\\(a_1,a_2,d)=1}}
           (1+V|\xi-a/d|)^{-N} . \label{eq:complete}
\end{align}
Here \(V\) denotes a length, distinct from the form \(V(a)\).
Counting in annuli of radii \(2^j/V\) bounds the inner sum by
\(O_N(1+(d/V)^2)\) for \(N>5\). If all distances exceed \(L^D/V\)
one can extract a further \(L^{-D}\) by increasing \(N\). Thus the
terms \(d>L^{D'}\) cost
\(O_{\log}(L^{-D'/2}+q^{3/2}/V^2)\).
At \(V=B/L^G\) the last ratio is \(O(X^{-2\eta}L^{2G})\) for any
fixed \(G\). In particular any such box contains at most
\(O(L^{C'} V^2/q)\) points of the conic, with \(C'\) independent
of \(G\).

Use the Fej\'er kernel \(M^{-1}|\sum_{0\le j<M}e(jx)|^2\) at
\(x=\tau'\cdot w\), with \(M=\lceil L^{C_2+C'+3}\rceil\).
On resonances the kernel is at least \(M/2\) for large \(X\).
Its sum against \(\Phi(w/B)\) on the conic exceeds twice the
constant contribution. A nonconstant mode \(1\le m<M\) therefore
has modulus \(\gg B^2/(qL^{C_2})\). Applying \eqref{eq:complete} at
\(m\tau'\) and choosing \(D',D\) successively large gives
\[
       \tau'=p/v_0+\epsilon',\qquad
       v_0\llog1,\qquad |\epsilon'|\llog B^{-1}.
\]
If \(\lambda'=|\epsilon'|>0\), every resonance lies in one of
\(O(1+v_0\lambda' B)\) strips of width \(O(Z_1/(K\lambda'))\)
by considering \(\|v_0\epsilon'\cdot w\|_{\T}\).
Cover a strip by \(O((B/V)(1+Z_1/(K\lambda' V)))\) boxes.
Relative to \(B^2/q\) the count is
\(\llog L^{-G}+Z_1/(K\lambda' B)\), where the logarithmic factor is
independent of \(G\). Choose \(G\) large. The density lower bound now
gives \(|\epsilon'|\llog1/(KB)\), also valid when \(\lambda'=0\).

It follows that \(t\) is within \(O_{\log}(1/A)\) of a point of
order \(u\mid qv_0\). This point is unique across the moduli, since
distinct candidates have distance \(\gg_{\log}R^{-2}\).
For fixed \(u,v_0\) the moduli are multiples of \(u/(u,v_0)\),
of relative frequency \(O(v_0/u)\). Using \eqref{eq:directions}
and summing over \(v_0\llog1\) gives the required saving for \(u\)
above a sufficiently large logarithmic power. Smaller orders place
\(t\) in \(\EE_{E_0}\) for a fixed \(E_0\).

\subsection{A difference bound on a composite conic}

We now take \(R^{3/5}<B<R^{3/4}X^\eta\). In this and the shorter
range \eqref{eq:power} implies \(R\ge X^{.006}\). In particular
\(B=o(q)\). The following distinction between the intersection
of two conics and the multiplicity of a given difference is useful
when \(q\) has many prime factors.

\begin{lemma}[Differences on a conic]\label{lem:diff}
Let \(\mathcal W\) be a set of \(m\ge B^2/(qL^{C_2})\) directions
of one unit norm modulo \(q\). Then
\[
             |\mathcal W-\mathcal W|\ge m^2 X^{-5\eta}
\]
for all sufficiently large \(X\).
\end{lemma}
\begin{proof}
Among \(g\mid q\) and two-dimensional classes modulo \(g\) choose
a class maximizing \(g^\eta\) times its occupancy. Denote its
occupancy by \(m'\), so \(m'\ge m/g^\eta\). For \(e\mid q/g\)
each subclass modulo \(ge\) has at most \(m'e^{-\eta}\) points.
For a pair from the chosen class write \(w-w'=gy\).
The proportion with \((q/g,y_1,y_2)>X^\eta\) is at most
\(\tau(q)X^{-\eta^2}=o(1)\), by summing over the possible common
divisors. We can discard the diagonal as well since
\(m\gg_{\log}R^{1/5}\).

Fix a remaining difference. For \(p\mid q/g\) with \(y\ne0\bmod p\)
subtracting the two norm equations gives a nontrivial affine line.
Its intersection with the unit conic has at most two points. Indeed
a line contained in a norm fibre would have isotropic direction and
base point orthogonal to that direction. In two dimensions the latter
point would also be isotropic. When \(y=0\bmod p\) there are at most
\(p+1\) choices. The product of these exceptional primes is at most
\(X^\eta\). Since \(q\) is squarefree, the conditions modulo \(q/g\)
combine with the fixed class modulo \(g\) to determine classes
modulo \(q\). Each has bounded multiplicity in the box of size \(B\).
The multiplicity of a difference is therefore at most
\(O(1)^{\omega(q)+1}X^\eta\). Dividing the retained pair count by
this bound proves the lemma.
\end{proof}

\subsection{Rank and rational centres}

For a full-rank lattice in fixed dimension containing independent
vectors in a fixed ball, the number of points in any fixed ball is
\(O(1/\det\Lambda)\). Indeed rounding coordinates in the independent
vectors bounds the covering radius of their sublattice, hence that
of the lattice. The cells about the points have disjoint interiors
in a bounded enlargement. We use this observation also in dimension
two after a change of basis.

Associate to every resonance its nearest integer \(n_w\) and the point
\[
        \big(w/B,\ (K/Z_1)(\tau'\cdot w-n_w)\big).
\]
These points and their differences lie in a fixed ball in a lattice of
determinant \(K/(Z_1B^2)\). If they span three dimensions,
Lemma~\ref{lem:diff} contradicts the volume bound, because
\[
     \frac{(B^2/q)^2}{B^2/K}\asymp\frac{\sqrt X}{R^3}\ge X^{1/20}.
\]
The projections span two dimensions since a line through zero has at
most two primitive directions. Thus all resonances lie on a graph
\(n_w=(p/d)\cdot w\) with \((p_1,p_2,d)=1\).

Choose two resonances of largest absolute determinant \(D_*\).
In this basis every direction has coordinates bounded by 1 and
every difference by 2. The kernel lattice \(p\cdot w=0\bmod d\)
has determinant \(d/D_*\) in this basis and contains the standard
basis. If \(m_0\) is the total number of resonances, we obtain
\begin{equation}\label{eq:maxdet}
 m_0\ll D_*/d,\qquad
 D_*\gg_{\log}d X^{-5\eta} B^4/R^2,\qquad
 d\llog X^{5\eta}R^2/B^2 .
\end{equation}
Solving the two resonance equations gives
\(|\tau'-p/d|\ll B Z_1/(K D_*)\). Thus the corresponding original
centre \(t_0\) satisfies
\begin{equation}\label{eq:medradius}
          |t-t_0|\llog X^{5\eta}R^2/(A B^2 d).
\end{equation}
The number of resonances \(m_0\ll B^2/d\) and
Lemma~\ref{lem:pre} allow us to keep only \(d\le h L^{C_3}\) for
\(C_3\) sufficiently large. For the retained groups the relative
bound is \(O_{\log}(1)\) since \(h\le q<B^2\) for large \(X\).

For fixed \(t\), split \(d\asymp D,\ h\asymp H_1\) dyadically and put
\(U=4DH_1\). A disc of radius \(\rho\) about \(t\) contains at most
\begin{equation}\label{eq:centres}
                 O(1+\rho U^2+\rho^2U^3)
\end{equation}
rational points of order at most \(U\). Indeed collinear points have
spacing at least \(U^{-2}\). Otherwise three of the triples
\((p_1,p_2,u)\) are linearly independent. The map
\((p,u)\mapsto ((p-ut)/(U\rho),u/U)\) puts them in a fixed ball in a
lattice of determinant \(1/(\rho^2U^3)\), proving the bound. Boundedly
many lifts suffice across an edge of the torus.

Each centre permits at most \(\tau(u)\) choices of \(h\), each
accounting for a proportion \(O(1/H_1)\) of the moduli.
With \(\rho\) from \eqref{eq:medradius} the two nonconstant terms of
\eqref{eq:centres}, divided by \(H_1\), are bounded up to logarithms by
\[
 X^{10\eta}\frac{R^5}{\sqrt X B^3},\qquad
 X^{15\eta}\frac{R^8}{X B^4},
\]
using \(D\llog X^{5\eta}R^2/B^2,\ H_1\ll R\). The fractions are at most
\(X^{-1/50},X^{-4/25}\), respectively. For the constant term use
\(\tau(u)\ll_\eps H_1^{2\eps} L^{O(1)}\) since \(d\le hL^{C_3}\).
This suffices unless \(H_1\) and hence \(d\) are logarithmically
bounded. In that event \eqref{eq:pre} suffices if \(m_0<B^2L^{-C_4}\)
for a large fixed \(C_4\). Otherwise \(D_*\gg m_0d\) gives the
improved radius \(O_{\log}(1/A)\) after division by \(q\). We have
again reduced the exceptional frequencies to \(\EE_{E_0}\).

\section{Short directions}\label{sec:short}

For \(B\le R^{3/5}\) we collect directions resonant for at least
one modulus. A determinant gives a relation locally. To extend it
we control cancellation in the denominator by a resultant and
return to the original labels at each enlargement. The density
parameter \(C_5\) is fixed last, after the radii in
\eqref{eq:Schur}, as detailed in Section~\ref{sec:constants}.

\subsection{Rational labels on a line}

Put \(Z_+=X^{\eta/4}\) and fix \(C_5>0\). Suppose at least
\(B^2 L^{-C_5}\) distinct primitive directions \(w\), \(|w|\ll B\),
satisfy
\(\|q_w t\cdot w\|_{\T}\le Z_+/K\) for some \(q_w\asymp R\).
Use one real lift of \(t\) and choose once and for all a label
\(y_w=n_w/q_w\) at each such point. Then
\begin{equation}\label{eq:Delta}
  |t\cdot w-y_w|\le \Delta,\qquad
  \Delta\asymp Z_+B^2/\sqrt X\ll X^{\eta/4}R^{-32/15}.
\end{equation}
We choose the absolute constant in \(\Delta\) large enough for the
first inequality. Recall \(X\le R^{167}\) in this range.

\begin{lemma}[Extension on a dense line]\label{lem:line}
Suppose an integer parameter \(j\) ranges over an interval of length
\(\asymp B\) and \(\gg_{\log}B\) sites carry fixed rational labels
\(y_j\) of denominator at most \(2R\) satisfying
\[
        |y_j-(T+\lambda j)|\le\Delta .
\]
Assume \(|T|+|\lambda|\le X^{O(1)}\), as holds for our lines.
There are coprime polynomials \(P_1,Q_1\) over \(\Q\), with jointly
primitive integer coefficients of height \(X^{O(1)}\), such that
\(Q_1(j)y_j=P_1(j)\) at all labelled sites. Writing
\(n=\deg Q_1\), one has \(0\le n\le9,\ \deg P_1\le n+1\), and
\begin{align}
 1\le |[j^n]Q_1|&\llog RX^\eta/B^n,\notag\\
 |[j^{n+1}]P_1-\lambda[j^n]Q_1|
     &\llog RX^\eta\Delta/B^{n+1}.\label{eq:lead}
\end{align}
Outside \(o(BL^{-C})\) sites for every fixed \(C\), the common
divisor of \(P_1(j)\) and \(Q_1(j)\) is at most \(X^\eta\).
\end{lemma}

\begin{proof}
Bisect half-open intervals, at each stage retaining the child of
greater density of labels. Stop at length
\(H\asymp\min(B,R^{1/1000})\). Every ancestor has density
\(\gg_{\log}1\). Translate the integral origin to the beginning of the
last interval. Form the matrix with columns
\[
        1,j,\ldots,j^{10},\qquad y_j,jy_j,\ldots,j^9y_j .
\]
In a 21-row minor subtract the affine part from each of the last ten
columns using the first eleven. Multiplying by the label denominators
gives an integer of absolute value
\[
  \ll R^{21}H^{100}\Delta^{10}
   \ll R^{-7/30+10\cdot167\eta/4}=o(1).
\]
The exponent 100 is the sum of the degrees in the two groups before
multiplication by the labels. The first eleven columns are independent,
as the last interval has polynomially many sites. Thus a nontrivial
relation \(Q_1(j)y_j=P_1(j)\) exists there, with \(Q_1\ne0\),
\(\deg Q_1\le9,\ \deg P_1\le10\). Maximal nonzero minors after
clearing denominators give coefficients of polynomial height.
Cancel common factors, temporarily losing at most nine sites, and
remove the joint content. The height remains polynomial by the
fixed-degree factor bound, also after undoing the translation. For
zero numerator take \(Q_1=1\).

All common divisors of the two values divide a fixed nonzero
integer \(M_*\le X^{O(1)}\), by the resultant or the constant
polynomial in the constant case. If \(g\) divides both values at
eleven distinct sites \(j_i\), the Vandermonde adjugate applied to
the two coefficient vectors gives
\[
              g\ \bigm|\ \prod_{i<j}(j_i-j_j)
\]
by joint primitivity. For any \(g>X^\eta\) dividing \(M_*\), an
interval of length strictly less than \(X^{\eta/55}\) therefore
has at most ten such sites. In an interval of length \(H'\ge H\)
the total number of bad sites is
\begin{equation}\label{eq:bad}
   O\big(\tau(M_*)(1+H'X^{-\eta/55})\big)=o(H'L^{-C})
\end{equation}
for any fixed \(C\), since \(H\) grows as a positive power of \(X\).

On a covered interval of length \(H'\) the other labelled sites give
\[
 |Q_1(j)|\le 2RX^\eta,\qquad
 |P_1(j)-(T+\lambda j)Q_1(j)|\le2RX^\eta\Delta.
\]
Select eleven with mutual distances \(\gg_{\log}H'\) by successively
excluding small neighbourhoods of selected sites. Lagrange
interpolation bounds both polynomials throughout the parent interval
by the same bounds times a fixed power of \(L\). At any labelled
site of the parent the integer
\[
    q_j\big(P_1(j)-y_jQ_1(j)\big)
          \llog R^2X^\eta\Delta
          \llog R^{-2/15+5\cdot167\eta/4}
\]
vanishes, where \(q_j\) is the label denominator. A zero of \(Q_1\)
there would also be a zero of \(P_1\). The argument recovers any
temporarily lost sites, also when the starting interval is the whole
line, by interpolating on that interval. At the next step the two
bounds are taken afresh from the labels on the enlarged interval.
There is consequently no accumulation of logarithmic losses.

On the whole interval the same interpolation bounds, in a coordinate
scaled by \(B\), give bounds for the coefficients of the two
polynomials. Terms of \(P_1\) above degree \(n+1\), if present, have
integral leading coefficient of absolute value less than 1 since
\(RX^\eta\Delta=o(1)\). Removing them in descending order and reading
off the two leading coefficients gives \eqref{eq:lead}. The leading
coefficients used here are invariant under translation.
\end{proof}

\subsection{Five transverse directions}

\begin{lemma}[Common centre]\label{lem:common}
Under the density hypothesis of \eqref{eq:Delta} there is a rational
point \(t_0\) of order \(u\le2RX^{2\eta}\) such that
\(t_0\cdot w=y_w\) for every selected direction and
\(\abs{t-t_0}\llog\Delta/B\).
\end{lemma}

\begin{proof}
Use the five families of lines in directions
\[
             (1,0),\ (0,1),\ (1,1),\ (1,2),\ (1,3).
\]
For each family there are \(O(B)\) lines. Exclude from consideration
as intersection points the sites on lines with fewer than
\(c_0 B L^{-C_5}\) labels, for a sufficiently small constant \(c_0\).
At least half the sites remain. Apply Lemma~\ref{lem:line} on each
dense line using its original labels and slope \(\lambda=t\cdot e_i\)
in the integral direction \(e_i\). By \eqref{eq:bad} there is a common
site where cancellation is at most \(X^\eta\) on all five lines.
Let \(v_*\le2R\) be the reduced denominator of its label.

If two denominator polynomials are constant, their absolute values
are \(v_* g_i\) with \(g_i\le X^\eta\). The corresponding affine
functions have slopes within \(O_{\log}(\Delta/B)\) of the true
slopes, by the span of the labelled sites. Solving for the two
coordinates produces a rational \(t_0=p/u\) with
\(u\le3v_*X^{2\eta}\), since the determinants of distinct directions
have absolute value at most 3. Here
\(Ru(B|t-t_0|+\Delta)=o(1)\) by \eqref{eq:Delta}.

Otherwise choose four nonconstant denominators. Reduce the four
ratios of the leading coefficients in \eqref{eq:lead} to \(a_i/m_i\).
Then
\[
 m_i\le M'\llog RX^\eta/B,\qquad
 |m_i t\cdot e_i-a_i|\le E'\llog RX^\eta\Delta/B^2 .
\]
For any three directions the integer linear relation with their
pairwise determinants as coefficients holds exactly for the true
slopes. Inserting the rational slopes and clearing denominators costs
\(O((M')^2 E')\llog X^{13\eta/4}R^3/\sqrt X=o(1)\).
The relation is therefore exact. The four slopes come from a single
rational vector \(t_0=p/u\) in lowest terms.

For each pair \(u\mid6\,\mathrm{lcm}(m_i,m_j)\). Every prime power
in \(u/(u,6)\) must thus occur in at least three of the four
denominators. With \(m_1\ge m_2\ge m_3\ge m_4\),
\[
 u\le6(M')^{4/3},\qquad u/m_2\le6(M')^{1/3}.
\]
Solving with the largest two gives \(u|t-t_0|\ll(M')^{1/3}E'\).
Consequently
\[
 Ru(B|t-t_0|+\Delta)
 \llog X^{2\eta}\frac{R^{7/3}B^{2/3}}{\sqrt X}=o(1).
\]
In either case the distance between \(t_0\cdot w\) and \(y_w\) is
less than \(1/(2Ru)\) for every selected \(w\), so these rationals
are equal, including on all lines discarded at the outset.

If \(u>2RX^{2\eta}\), the reduced denominator \(v_w\) of each label
divides \(u\), and \(u/v_w>X^{2\eta}\) divides \(p\cdot w\).
For each such divisor \(d\mid u\) the kernel lattice has index \(d\).
The box contains \(O(1+B^2/d)\) primitive directions by the
volume bound in rank two and the bound of two in rank one. Summing over divisors gives
\(O(\tau(u)(1+B^2X^{-2\eta}))\), contradicting the density.
Finally the largest determinant of two selected directions is
\(\gg_{\log}B^2\), by the same change of basis with the full lattice.
Solving for \(t-t_0\) proves the asserted radius.
\end{proof}

\subsection{Returning from a wide band}

Let \(a=a_1\), \(G_w=\sum_q T_{qw}a\). Each summand is supported
on \(|z|\ll A\), has absolute value at most \(\|a\|_\infty\), and
obeys its original mask. Two compatible masks prescribe one unit
norm class modulo \([q,q']\ll A\). Covering the support by complete
boxes and using \eqref{eq:progression-moment} gives
\begin{equation}\label{eq:physical}
      \sum_w\|G_w\|_2^2\llog B^2A^2\|a\|_\infty^2 .
\end{equation}
This is the only use of the projected supremum norm in the
directional argument.

Let \(\mathcal U\) be the union of discs of order \(u\le U_*=2RX^{2\eta}\)
and common radius \(\rho=L^{O_{C_5}(1)}Z_+/A\), large enough for
Lemma~\ref{lem:common}. Set \(\widehat{a^+}=\one_{\mathcal U}\widehat a\).
For fixed \(w\) the transform of \(T_{qw}a\) is
\(W(qt\cdot w)\widehat{M_{qw}a}(t)\). Outside the union over \(q\)
of its wide bands the sum is negligible in \(L^2\) to any power
of \(X^{-1}\), by the decay of \(W\). Off \(\mathcal U\) at most
\(B^2L^{-C_5}\) directions have a wide band at \(t\). Applying Cauchy
in \(w\) and then in \(t\) gives
\[
 \Big|\Big\langle a-a^+,\sum_wG_w\Big\rangle\Big|
 \le X^{-10}+\|a\|_2
     \Big(B^2L^{-C_5}\sum_w\|G_w\|_2^2\Big)^{1/2}=:\mathcal D .
\]
The other pairing is bounded by \(\sqrt{V(a^+)V(a)}\) by positivity.
Thus \(V(a)\le V(a^+)+2\mathcal D\).

The original discs are disjoint since \(\rho U_*^2=o(1)\).
Their images under multiplication by \(q\) need not be disjoint.
At a fixed image point, group first by \(h\mid q\) and dyadic
image order \(d\asymp D\). The number of different image centres
in that group is
\begin{equation}\label{eq:overlap}
         M_D\ll(1+q\rho D^2)^2
\end{equation}
by spacing \(\gg D^{-2}\) in the two-dimensional torus. Apply
Cauchy's inequality over these centres, then Lemma~\ref{lem:pre}
within each centre. The split by \(h,D\) costs a fixed logarithmic
power independent of \(C_5\).

In the wide band, with \(\tau'=p/d+\epsilon'\) and
\(|\epsilon'|\le q\rho\),
\[
   d\|p\cdot w/d\|_{\T}\le U_*(Z_+/K+O(q\rho B))=o(1).
\]
Indeed \(R^2B^2/\sqrt X\le X^{-1/50}\). Thus \(d\mid p\cdot w\)
and the number of directions is \(O(1+B^2/d)\) by the kernel count.
The tail of the wide band is again negligible. At fixed original
\(t\) there is a single centre of order \(u\). For each \(h\mid u\)
at most \(2R/h\) moduli can occur. Using both bounds in \eqref{eq:pre}
with \eqref{eq:overlap}, the relative cost for this \(h\) is at most
a fixed logarithmic factor times
\begin{equation}\label{eq:relative}
       (1+R^2\rho^2d^4)\left(\min(1/h,1/d)+B^{-2}\right).
\end{equation}
The constant part sums to at most
\(\tau(u)(u^{-1/2}+B^{-2})\). For the remaining part use
\(\min(1/h,1/d)\le1/d,\ d\le U_*\) and \(A^2\asymp X/B^2\).
The resulting bound is
\[
       \llog X^{10\eta+o(1)}
           \left(\frac{R^5B^2}{X}+\frac{R^6}{X}\right).
\]
The two fractions are at most \(X^{-7/100}\) and \(X^{-1/10}\).
The only logarithmic dependence here on the width of the original
discs occurs in this power-saving contribution.

\subsection{Choice of constants and conclusion}\label{sec:constants}

For \(u>L^{C_6}\) the constant part of \eqref{eq:relative} suffices,
using \(\tau(u)\ll_\eps u^\eps\) with \(\eps\) small enough that
\(U_*^\eps/B^2\) saves a power. For \(u\le L^{C_6}\) use the decay
of \(W\) outside \(\|\tau'\cdot w\|_{\T}\le L^{C_7}/K\) and the
second bound in \eqref{eq:pre}. In the narrower band use the first
bound there when \(m_0<B^2 L^{-C_8}\). Otherwise two directions
have determinant \(\gg B^2 L^{-C_8}\). The exact kernel condition
and \(|\epsilon'\cdot w|\ll q\rho B<1/2\) give
\(|\epsilon'\cdot w|\le L^{C_7}/K\). Inverting these two rows gives
\[
             |t-t_0|\ll L^{C_7+C_8}/(qKB)
                    \ll L^{C_7+C_8}/A .
\]
On the resulting low-order discs \(|\widehat{a^+}|\le|\widehat a|\).

Choose the energy saving in \eqref{eq:V} larger than twice \(J_1\)
plus the fixed losses. After fixing \(C_0,C_*\), choose the long
and intermediate direction constants and \(C_6,C_7,C_8\), in that
order, to cover those losses and the dyadic sums. The constant
part of \eqref{eq:relative} and the last displayed radius are
independent of \(C_5\). Choose \(E_0\) to contain all the resulting
low-order discs in \(\EE_{E_0}\), then fix \(E>E_0+2\) and take
\(N\) large in \eqref{eq:Schur}. Only now choose \(C_5\) large
enough to absorb \(L^{5E/2+C_0}\) in \eqref{eq:physical} after the
factor \(L^{-C_5/2}\) in \(\mathcal D\). Every enlargement of the
wide discs by a fixed logarithmic power is harmless in the estimates
with a power saving.

This proves Proposition~\ref{prop:high}. The proof includes the
modulus 1. Indeed \(R\le B^{4/3}X^{-4\eta/3}\) is in the long range,
and all remaining blocks, even among the small parts, have
\(R\ge X^{.006}\), exactly the lower bound used in
\eqref{eq:Delta} and the interpolation estimates.

\section{Comparison on a single Gaussian line}\label{sec:low}

The partition of the low frequencies must work for every \(q\).
With a single component of denominator \(u\) fixed, a class modulo
\(ur\) lifts through \(s\) because \((ur,s)=1\). No coprimality
between \(u\) and \(r\) enters this step. For \(m\ge1\) write
\[
 \mathcal E(Y;m)=
 \max_{(b,m)=1}\sup_{2\le y\le2Y}
 \left|\pi(y;m,b)-\frac{\Li(y)}{\vphi(m)}\right|.
\]
The classical Bombieri--Vinogradov theorem \cite{Bom} gives, for
each \(J>0\),
\begin{equation}\label{eq:classic}
           \sum_{m\le Y^{.31}}\mathcal E(Y;m)\ll_J Y L^{-J}.
\end{equation}

Partition \(\EE_E\) measurably by taking the least available
denominator and then the lexicographically first numerator.
This partition is independent of \(q\). Fourier inversion expresses
\(a_0\) as an integral of functions
\begin{equation}\label{eq:atom}
 a_*(z)=e(j\cdot z/u)g(z/A),\qquad
 g(x)=\phi(x)e(\xi\cdot x),\qquad
 u\le L^E,\quad |\xi|\le L^E ,
\end{equation}
changing signs of frequencies if necessary. By the integral triangle
inequality in \(\ell^1(\qq)\), the cost of the superposition is at most
\begin{equation}\label{eq:mink}
 \left(\int_{\EE_E}|\widehat f_1(t)|\dd t\right)
 \sup_{a_*}\sum_{q\in\qq}|C_q(a_*)-C_r(a_*)/s|.
\end{equation}
The first factor is bounded in Lemma~\ref{lem:project}. In the second
factor \(u,j,\xi\) are fixed throughout the modulus sum. We choose
\(\kappa>E+1\), so \((ur,s)=1\), even when \(u\) and \(r\) have a
common factor.

\begin{lemma}[Lifting along a line]\label{lem:lift}
Fix \(v\) primitive, \(w=iv\), and \(b_1\in\Z^2\) with \(b_1\cdot v=1\).
If \((Nv,q)=1\), the difference of the two inner sums in
\eqref{eq:Cq} at fixed \(z\cdot v=\ell\), with coefficient
\eqref{eq:atom} and without \(\lambda(\ell)\), is
\begin{equation}\label{eq:lift}
 \frac{I_v(\ell)}{u q}J_{r,v}(\ell)(\rho_\ell(s)-1)
 + O\big(L^E u\rho_\ell(r)(\rho_\ell(s)+1)\big).
\end{equation}
Here
\begin{align*}
 I_v(\ell)&=\int_{\R}g\big((\ell v/Nv+t w)/A\big)\dd t,\\
 J_{r,v}(\ell)&=\sum_{j'\bmod ur}e(j\cdot(b_1\ell+j'w)/u)
       \one_{\ell^2+((b_1\cdot w)\ell+j'Nv)^2\equiv c\res r}.
\end{align*}
We have \(\sup |I_v|+\Var I_v\ll L^E A/B\), and \(J_{r,v}\)
has period \(ur\) and absolute value at most \(u\rho_\ell(r)\).
\end{lemma}

\begin{proof}
The integral points on the line are \(z=b_1\ell+j'w\). Their second
coordinate in the rotated frame is
\[
 k=z\cdot w=(b_1\cdot w)\ell+j'Nv,\qquad Nz\,Nv=\ell^2+k^2 .
\]
The parameter \(j'\) therefore traverses the \(k\)-classes bijectively
modulo \(r\), proving the bound on \(J_{r,v}\). Each admitted class
modulo \(ur\) lifts to exactly \(\rho_\ell(s)\) classes modulo \(urs\):
adding \(ur\) to \(j'\) changes \(k\) by a unit modulo \(s\).
The exponential in \eqref{eq:atom} is constant on each original class.

For one progression of step \(m\), summing a compactly supported
function of bounded variation differs from \(1/m\) times its integral
by at most its variation, by integrating over successive intervals
of length \(m\). Along our line the variation is \(O(L^E)\), since
the support has length \(O(A/B)\) and the derivative is
\(O(L^E B/A)\). Translation to the perpendicular foot \(\ell v/Nv\)
removes the dependence of the integral on the choice of \(b_1\).
The derivative in \(\ell\) of the integrand there is
\(O(L^E/(AB))\), with \(\ell\)-support of length \(O(AB)\).
This proves the stated variation bound. Subtracting the sum of
step \(ur\) divided by \(s\) from that of step \(urs\) gives
\eqref{eq:lift}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:bilin}]
If \((Nv,r)>1\) both masks vanish. When \((Nv,r)=1\) and
\((Nv,s)>1\), only the smaller modulus remains. Its contribution
per direction, including \(1/s\), is \(\llog A^2/q\). For fixed \(v\)
\[
 \sum_{\substack{q\le Q\\ (Nv,s)>1}}q^{-1}
   \ll L\sum_{\substack{p\mid Nv\\p>P}}p^{-1}\ll L^2/P.
\]
The total error term of \eqref{eq:lift}, summed over directions,
coordinates and moduli, is at most
\[
          X^{o(1)}Y B^2 Q\ll X^{.998+o(1)} .
\]
Here one needs the strict margin between .348 and .35.

All retained prime coordinates exceed \(uq\). For the main term use
the unit mean modulo \(uq\), which splits by \((ur,s)=1\) as
\begin{equation}\label{eq:unitmean}
 \E^*_{\ell\bmod ur}J_{r,v}(\ell)\,
  \left(\prod_{p\mid s}\frac{p-\chi(p)-1-(\frac cp)}{p-1}-1\right).
\end{equation}
Reduction of units from \(ur\) to \(r\) has equal fibres. Thus the
first factor is \(\llog u\) by \eqref{eq:circle}, cancelling the
\(1/u\) in \eqref{eq:lift}. The second is \(O(L/P)\). The integral
against the prime density, summed over the moduli and directions,
is consequently \(\llog X/P\).

For the error in partial summation, completion of the classes gives
\[
 \sum_{\ell\bmod uq}|J_{r,v}(\ell)|(\rho_\ell(s)+1)
    \llog u^2q .
\]
Indeed the first factor sums over \(ur\) with cost
\(u^2\sum_{\ell\bmod r}\rho_\ell(r)\), and the second sums over
\(s\) with cost \(O_{\log}(s)\). The variation bound now gives
\(O_{\log}(Yu\,\mathcal E(Y;uq))\) per \(q\) after summing over
\(O(B^2)\) directions. Since \(uQ\le Y^{.31}\) and \(q\mapsto uq\)
is injective, \eqref{eq:classic} gives any desired logarithmic saving.
All powers lost in \eqref{eq:mink} can be paid by increasing that
saving and then \(\kappa\). The exponents in the complete-class estimates
are independent of \(\kappa\).

For \(a_1\) use Proposition~\ref{prop:high} on dyadic blocks on both
sides, collecting identical \(r\)'s with \(\sum_s1/s\ll L\).
This proves the comparison.
\end{proof}

\section{Free variables and root spacing}
\label{sec:typeone}

In the first form of Lemma~\ref{lem:choice} the free variable is
\(n/d\). After smoothing the endpoints inward on scale \(XL^{-H'}\)
the sum is a linear combination of expressions
\begin{equation}\label{eq:free}
 \sum_{d\le 2X^{.549}} a_d
 \sum_{\substack{n=\ell^2+m^2\\ d\mid n,\ n\equiv c\res q}}
                \lambda(\ell) G_d(n/X).
\end{equation}
Here \(a_d\ll L^C\tau(d)^C\). The smooth function \(G_d(x)\) includes
the cutoff \(w(Xx/(dX^{.451}))\), the factor \(1/\log(Xx)\)
and possibly \(\log(Xx/d)\). It is supported in a fixed compact
subinterval of \((0,\infty)\). Its derivatives of each fixed order,
including up to two logarithmic derivatives in \(d\), cost only fixed
powers of \(L\). Derivatives of \(w\) localize its argument to
\([1,2]\). Earlier cutoffs on the other variables belong to \(a_d\).

\subsection{The nonzero frequencies}

Only \((d,q)=1\) contributes. Write
\(\rho(d)=\#\{\nu\bmod d:\nu^2\equiv-1\bmod d\}\).
Replace the divisibility by \(m\equiv\nu\ell\bmod d\).
When \((d,\ell)=1\) this is exact. Otherwise \(\ell\mid d\), and
both the old and new conditions imply \(\ell\mid m\). Every new
solution still has \(d\mid n\). Thus the representation and divisor
multiplicities at each pair cost \(X^{o(1)}\), and the total error
is \(O(QYL^H X^{o(1)})\). 

Put \(P_{\ell,d}(v)=G_d((\ell/Y)^2+v^2)\), and use the negative sign
in the real Fourier transform. Poisson summation in \(m\) gives for
the inner sum of \eqref{eq:free}
\begin{equation}\label{eq:poisson}
 \frac Y{dq}\sum_{\nu^2\equiv-1\res d}\ \sum_{k\in\Z}\ \sum_\ell
 \lambda(\ell)\widehat P_{\ell,d}\left(\frac{kY}{dq}\right)
 e\left(\frac{k\ell\nu\ol q}{d}\right)
 \sum_{j^2\equiv c-\ell^2\res q}e\left(\frac{kj\ol d}{q}\right).
\end{equation}
The inverses are taken in the denominators of the respective phases.

\begin{lemma}[Root spacing]\label{lem:spacing}
For \(T\le d<2T,\ (d,q)=1\), the labels
\(x_{d,\nu}=\nu\ol q/d\bmod1\), \(\nu^2\equiv-1\bmod d\), have
bounded multiplicity in every arc of length \(1/(4qT)\).
\end{lemma}
\begin{proof}
We recall the argument from \cite[Section~3]{OGP}. For \(d>1\)
the kernel of the map \(\Z[i]\to\Z/d\Z,\ i\mapsto\nu\), has a
generator \(a+ib\) of norm \(d\). It is primitive since it divides
\(i-\nu\). Multiplication by a unit arranges \(b>0,\ |a|\le b\).
Write \(b\nu+a=kd\). Then
\[
      \nu/d=k/b-a/(bd),\qquad ka\equiv1\pmod b .
\]
The reduced fractions \(k/b\bmod1\) have spacing at least \(1/(2T)\)
and each fixes \(b\) and \(a\bmod b\), hence at most three possible
generators and labels. Multiplication of the given arc by \(q\)
followed by enlargement at both ends by \(1/T\) admits boundedly
many fractions. The modulus 1 adds a single label.
\end{proof}

For \(S(t)=\sum_{n\le N}c_ne(nt)\), averaging \(|S|^2\) over the
centred arcs and bounding variation by \(2\int |SS'|\) yields
\begin{equation}\label{eq:largesieve}
       \sum_{d,\nu}|S(x_{d,\nu})|^2\ll(qT+N)\sum_n |c_n|^2.
\end{equation}
Indeed the arcs have bounded overlap and
\(\|S'\|_2\le2\pi N\|S\|_2\).

Fix a dyadic \(T\) and truncate the nonzero modes at
\(K_0=X^\eps Tq/Y\). Integration by parts to order \(M\) costs
\(O_M((1+Tq/Y)X^{-(M-1)\eps}L^{O_M(1)})\) for the tail before
polynomial factors. Take \(M\) sufficiently large. If \(K_0<1\)
only this tail occurs. To separate \(d\), write \(r'=d/T\) and insert
a smooth cutoff in \(r'\) equal to one on \([1,2]\), supported
in \([1/2,3]\). Fourier inversion in \(\log r'\) applies to
\[
     (r')^{-1}\widehat P_{\ell,Tr'}\big(kY/(Tqr')\big).
\]
The real integration defining \(\widehat P\) is over \([-2,2]\).
Derivatives in \(\log r'\) hit either the weight or its frequency
argument. In the second case \(v^j\partial_v^j\widehat P(v)\) is
uniformly logarithmically bounded by integration by parts. Two
derivatives give the common majorant \(O_{\log}((1+|\xi|)^{-2})\)
on the entire dual line. The exponential depends on \(d/T\)
and the coefficients on \(k,\ell\) and the dual parameter.

For each sign and each unit class \(d_0\bmod q\), group by \(n=k\ell\)
with \(k>0\). The resulting coefficients have the form
\[
 c_{n,d_0}=\sum_{\substack{k\ell=n\\1\le k\le K_0}} b_{k,\ell}
       \sum_{j^2\equiv c-\ell^2\res q} e(\pm k j\ol{d_0}/q),
       \qquad |b_{k,\ell}|\llog 1
\]
after extracting the integrable majorant. Each root count is at
most \(\tau(q)\) by squarefreeness. With \(N\asymp K_0Y\) we have
\(\sum_n|c_{n,d_0}|^2\ll N X^{o(1)}\) by the divisor bound.
There are \(O(T)\) labels, by counting generators. Apply Cauchy's
inequality over the actual labels, then \eqref{eq:largesieve}
separately in each \(d_0\). The cost per modulus is
\[
 \ll X^{o(1)}\frac{Y\sqrt T}{Tq}
        \sqrt{q(qT+N)N}
 \ll X^{O(\eps)}Y\sqrt{qT}.
\]
The first \(q\) under the radical accounts for the different coefficient
sequences. On summing over moduli and dyadic intervals this gives
\begin{equation}\label{eq:offzero}
      \ll X^{O(\eps)}\sqrt{X\,X^{.549}}\,Q^{3/2}
      \le X^{.9995+O(\eps)} .
\end{equation}
Choose \(\eps\) small enough for a power saving. The smaller-modulus
side costs at most a further harmonic factor.

\subsection{The zero mode}\label{sec:zero}

Write \(G_d^*(\ell)=\int_{\R}G_d((\ell^2+v^2)/X)\dd v\).
Its supremum and total variation are \(O_{\log}(Y)\).
The zero frequency including the coefficient is
\begin{equation}\label{eq:zero}
  \one_{(d,q)=1}\frac{a_d\rho(d)}{dq}
   \sum_\ell\lambda(\ell)G_d^*(\ell)\rho_\ell(q).
\end{equation}
If \((d,r)>1\), both expressions being compared vanish. When
\((d,q)=1\) subtraction gives
\(\rho_\ell(r)(\rho_\ell(s)-1)\). Its unit mean is
\(\bar\rho(r)(\bar\rho(s)-1)\llog 1/P\), and its absolute sum over
classes is \(\llog q\) by \eqref{eq:circle}. The mean terms together
cost \(O_{\log}(X/P)\). Partial summation bounds the remaining cost by
\[
    \llog Y\sum_{q\le Q}\mathcal E(Y;q)
        \sum_{d\le 2X^{.549}}\frac{|a_d|\rho(d)}d
    \ll_J XL^{-J}
\]
using \eqref{eq:classic}. If \((d,r)=1\) but \((d,s)>1\), complete
the coordinate range in boxes modulo \(r\) in the smaller term.
A common prime \(p>P\) then gives the total bound
\[
 \llog X\sum_{P<p\le Q}
   \left(\sum_{\substack{q\le Q\\p\mid q}}q^{-1}\right)
   \left(\sum_{\substack{d\le2X^{.549}\\p\mid d}}\tau(d)^{C+1}/d\right)
       \llog X/P .
\]
Here \(\rho(d)\le\tau(d)\) also for nonsquarefree \(d\).
This argument only uses a harmonic bound for the divisor coefficients
and works without change for \(d\le X^{.62208}\).

\subsection{Completion of the comparison}\label{sec:assembly}

\begin{proof}[Proof of Proposition~\ref{prop:comp}]
Choose the strip and rectangle exponents of Section~\ref{sec:remove}
and Lemma~\ref{lem:choice} first. After paying for the resulting
number of rectangles, fix the coefficient and divisor cutoffs.
For the free variables use \eqref{eq:offzero} and the zero-mode
comparison. For every remaining rectangle apply
Proposition~\ref{prop:bilin}, with the order of choices in
Section~\ref{sec:constants}. Finally take \(\kappa\) large enough to
absorb the fixed logarithmic factors multiplying \(1/P\). For
this fixed \(\kappa\) the Rankin bound in Section~\ref{sec:compare}
still saves every power of \(L\). The identity \eqref{eq:hb}
reassembles the original sums at both moduli. This proves the
proposition and completes the proof of Theorem~\ref{thm:bv}.
\end{proof}

\section{An upper sieve for a marked prime}\label{sec:ray}

For \(p\in\FI,\ p\le X\), the two rows are
\[
 (n,c)=
 \begin{cases}
 (X-p,X) & \text{for even }X,\\
 (p+a,-a)& \text{for fixed nonzero even }a .
 \end{cases}
\]
Impose \(1<n\le X\) and discard \(p\mid c\). This removes
\(O_a(1)+O(\log X)\) values, with no \(a\)-dependence in the first
row. We have \(d\mid n\) precisely when \(p\equiv c\bmod d\).
For fixed \(Z>0\) let \(z=X^Z\) and put
\[
 \Vh(z)=\prod_{l<z}(1-h_c(l))
       =(1+o(1))\frac{e^{-\gamma}\sS(c)}{ZL}.
\]
The asymptotic is uniform in our two rows by Mertens' formula.
The primes at least \(z\) dividing \(c\) have reciprocal sum
\(O_Z(1/z)\), and all other local corrections have a summable
quadratic tail.

Let \(S_d\) count the primes left with \(d\mid n,\ P^-(n)\ge z\).
We use the following version of the marked-prime sieve of
\cite{OGP}. Keeping the prime norm while sieving its coordinate
allows the marked prime to exceed the distribution level of
Theorem~\ref{thm:bv}.

\begin{proposition}[Cost of a marked prime]\label{prop:mark}
For a prime \(d\ge z,\ (d,c)=1\), put \(t=\log d/L\).
Suppose \(t\le1/2-2Z-\delta\) for fixed \(\delta>0\). For fixed
\(0<\eps<\min(\delta/2,2Z,1/4)\),
\begin{equation}\label{eq:ray}
 S_d\le (1+o(1))\frac{M(X)h_c(d)\Vh(z)}
                         {1/2-t-2Z-\eps}+E_d,\qquad
 \sum_d |E_d|\ll X^{1-\eps+o(1)} .
\end{equation}
\end{proposition}

\subsection{The measure on Gaussian generators}

Write \(U_m=(\Z[i]/m\Z[i])^\times\) with its uniform probability
measure. Consider Gaussian integers \(\alpha=u+iv\) with \(u,v>0\)
and \(N\alpha\le X\) a rational prime. Suppose an imposed condition
on \(U_m\) is invariant under independent changes of signs of the
two coordinates and is a linear combination of coset indicators
of subgroups with sum of absolute coefficients at most \(T_0\).
Its count equals
\begin{equation}\label{eq:raycount}
 \Li(X)\Pr_{U_m}(\text{condition})
        +O\big(T_0\sqrt X\log^C(2Xm)\big).
\end{equation}
Indeed the multiplicative Fourier coefficients of a coset indicator
have absolute sum 1. Sum over all generators of each prime ideal and
divide by four, using sign invariance to count the positive quadrant.
The sum over units kills characters nontrivial on the units. Each
remaining character defines a ray class character of conductor norm
at most \(m^2\), since \(\Z[i]\) is principal. Only the trivial
character gives the principal term. The standard prime ideal explicit
formula under the hypothesis \(\Hi\) gives an
error \(O(\sqrt X\log^C(2Xm))\) per character, uniformly in the
conductor. In fact truncating the weighted formula at height \(X\),
the zeros up to that height contribute
\(O(\sqrt X\log^2(2Xm))\) by the unit-interval zero count
\(O(\log(2m(|t|+2)))\), and partial summation suffices.
Prime ideal powers, inert prime ideals and the primes over divisors
of \(m\) fit within this error. This also explains the normalization
in \eqref{eq:raycount} since both split primes above a rational prime
are counted.

On \(U_l\) the event \(l\mid u\) has probability
\(g_0(l)=1/(l-\chi(l))\), where \(g_0\) in this section denotes the
coordinate density. For odd \(l\) the group has
\((l-1)(l-\chi(l))\) elements, and \(l\mid u\) picks out
\(i\mathbb F_l^\times\). At 2 there are two units and one such
element. Conditional on \(l\nmid u\), the probability of
\(N\alpha\equiv c\bmod l\) is \(h_c(l)\) by \eqref{eq:circle},
also when \(l\mid c\). The norm condition is a homomorphism fibre
when \(c\) is a unit. Intersections of the relevant cosets are empty
or cosets. Unions and complements at squarefree modulus \(m\)
therefore cost at most \(O(1)^{\omega(m)}\) in \eqref{eq:raycount}.

\subsection{The Selberg denominator}

\begin{proof}[Proof of Proposition~\ref{prop:mark}]
At \(d\) require \(N\alpha\equiv c\bmod d\) and \(d\nmid u\),
of probability \((1-g_0(d))h_c(d)\). At \(l\nmid d\) exclude
\(l\mid u\) and, for \(l<z\), also \(l\mid n\).
The local probability of the union is
\[
     H(l)=g_0(l)+(1-g_0(l))h_c(l)\one_{l<z}.
\]
Take \(U^2=X^{1/2-t-\eps}\). In the original count first put aside
prime coordinates \(u\le U\) and those dividing \(d\). Summed over
markers these cost
\[
          O_Z\big((X^{1/4}+X^{1/2-2Z})\sqrt X\big),
\]
since an integer \(n\le X\) has at most \(1/Z\) distinct markers
of size at least \(z\). Assign each such error to its actual marker.
For the remaining primes the coordinate sieve up to \(U\) is
legitimate. We can enlarge the sequence to all the Gaussian generators
in \eqref{eq:raycount}.

The Selberg upper sieve \cite[Chapters~7 and 11]{OC} gives main term
at most \(\Li(X)(1-g_0(d))h_c(d)/G(U)\), where
\[
      G(U)=\sum_{\substack{m\le U\\(m,d)=1}}\mu^2(m)
                  \prod_{l\mid m}\frac{H(l)}{1-H(l)} .
\]
Here the weight is supported on squarefree divisors up to \(U\),
bounded by 1 in absolute value in the usual optimal normalization.
The square involves least common multiples \(m\le U^2\) with at
most \(3^{\omega(m)}\) pairs per \(m\). Primes over divisors of \(m\)
lost through the restriction to \(U_m\) cost \(O(\omega(m))\)
per local sum. By \eqref{eq:raycount} the total remainder is
\[
      \ll X^{1/2+o(1)}\sum_d X^{1/2-\eps}/d
          \ll X^{1-\eps+o(1)}.
\]

Put \(\kappa_0=\pi\Psi/2\). Local multiplication gives
\[
 \Lcal_0=\prod_l\frac{1-g_0(l)}{1-1/l}
          =L(1,\chi)\Psi=\kappa_0/2 .
\]
To retain the cost of the roughness condition, split the odds as
\[
 \frac{H(l)}{1-H(l)}
   =\frac{g_0(l)}{1-g_0(l)}
   +\frac{h_c(l)\one_{l<z}}{(1-h_c(l))(1-g_0(l))}.
\]
Let \(e\) be the product of primes assigned to the second term.
The sum of the first odds over squarefree integers up to \(U/e\)
coprime to \(ed\), for \(e\le U\), equals
\begin{equation}\label{eq:odds}
 \frac{\prod_{l\mid ed}(1-g_0(l))}{\Lcal_0}\log(U/e)
        +O((\log(3L))^C).
\end{equation}
For clarity, the Dirichlet series with first odds has a factor
\(\zeta(1+s)\). For \(l\nmid ed\) the remaining factor is
\((1-l^{-1-s})(1+g_0(l)l^{-s}/(1-g_0(l)))\).
Its nonconstant coefficients have absolute sum \(O(l^{-2})\)
apart from finitely many primes. For \(l\mid ed\) it is
\(1-l^{-1-s}\). The absolute sum and the first logarithmic moment
of the remaining coefficients are \(O((\log(3L))^C)\), since
\(ed\le X^{O(1)}\), by splitting the deleted primes at \(L^2\)
and using Mertens' estimates below it. Convolution with \(1/n\)
proves \eqref{eq:odds}, including the error from extending the
leading coefficient to infinity.

Multiply by the second odds. The error sums to
\(O((\log(3L))^C/\Vh(z))\), since the extra factors
\(1/(1-g_0(l))\) change the Euler product by a bounded ratio.
Extending the main term to \(e>U\) adds only nonpositive terms.
The factors at \(e\) in \eqref{eq:odds} cancel the coordinate
denominators. Expanding the resulting Euler product and its
logarithmic derivative gives
\[
 G(U)\ge\frac{1-g_0(d)}{\Lcal_0\Vh(z)}
 \left(\log U-\sum_{l<z}h_c(l)\log l-o(L)\right).
\]
The sum is at most \(\log z+O(1)\) uniformly. As
\(M(X)\sim\kappa_0 X/L^2\), this proves \eqref{eq:ray}.
\end{proof}

\section{Five factors}\label{sec:five}

\subsection{The two mass estimates}

Fix \(D<3/20\), \(0<Z<D/2\), and let \(\mathcal A\) be the set in
either row of Section~\ref{sec:ray} after requiring \(P^-(n)\ge X^Z\)
and squarefreeness. The linear sieve \cite[Chapter~11]{OC} gives
\begin{equation}\label{eq:lower}
    |\mathcal A|\ge M(X)\Vh(z)(f(D/Z)-o(1)).
\end{equation}
Indeed \(h_c(l)\le1/l+O(l^{-2})\) gives the upper dimension-one
condition uniformly, by Mertens' theorem. All sieve divisors are
squarefree. We can omit 2 since \(n\) is odd, and omit primes
dividing \(c\) after discarding \(p\mid c\).
Theorem~\ref{thm:bv} supplies the total remainder, including any
fixed divisor power. Removal of the finitely many endpoint
exceptions costs \(O_a(X^{D+o(1)})\) across sieve moduli, with at
most a further logarithm for \(p\mid c\). As \(p\mapsto n\)
is injective, the rough integers lost to a square cost at most
\(\sum_{z\le j\le\sqrt X}(X/j^2+1)\ll X^{1-Z}+\sqrt X\).

For a marker \(d=X^t\) prime, \(z\le d<X^D\), apply the upper
linear sieve to the multiples of \(d\) at residual level \(X^{D-t}\).
The main bound in units \(M(X)h_c(d)\Vh(z)\) is
\(F((D-t)/Z)+o(1)\). For \(D-t<2Z\) sieve first to
\(X^{(D-t)/2}\). Mertens' formula for the ratio of the two products
converts \(F(2)\) to \(\Klin Z/(D-t)\), the same formula.
Here \(d\) is coprime to the small sieving divisors. A given
squarefree product has at most \(\tau\) choices of marker.
Thus absolute summation of all weighted errors follows from
\eqref{eq:bv}. One can first partition a compact \(t\)-range into
finitely many intervals and set the residual level at the right
endpoint. If small primes are pre-sieved, reserve a fixed arbitrarily
small exponent of level for them, use the fundamental lemma up to
\((\log X)^2\) with parameter tending to infinity after \(X\), and
then let the reserved exponent decrease to zero. The product of
the low and high moduli remains within \(X^D\). For a lower bound
use \(L_1U_2+U_1L_2-U_1U_2\) for the two lower and upper weights.
The relative errors tend to zero by the fundamental lemma and
continuity.

Put \(w(t)=(1-t/Y_0)_+\) and
\[
             \mathcal F(n)=\sum_{d\mid n,\ d\ {\rm prime}}
                              w(\log d/L).
\]
For \(Z<W<\min(D,Y_0)\), \(Y_0<b=1/2-2Z\), let \(H_W(t)\)
use \(F((D-t)/Z)\) through \(W\) and \(1/(b-t)\) thereafter.
Use the direct upper bound through \(W\), followed by
\eqref{eq:ray}, and restore discarded squares in the upper bound.
Mertens' theorem and \(h_c(d)=1/d+O(d^{-2})\) away from \(c\)
give
\begin{equation}\label{eq:fee}
 \frac{\sum_{p\in\mathcal A}\mathcal F(n)}{M(X)\Vh(z)}
 \le\int_Z^{Y_0}(1/t-1/Y_0)H_W(t)\dd t+o(1).
\end{equation}
To interpret the error, first fix the small level losses and mesh,
take the upper limit in \(X\), then refine the mesh and let the
losses decrease to zero. Both denominators stay bounded away
from zero on their respective compact intervals.

\subsection{The five-factor inequality}

For squarefree \(n\le X\) with \(\Omega(n)\ge6\) one has
\(\mathcal F(n)\ge6-\log n/(Y_0L)\ge6-1/Y_0\).
Each other \(n\) has nonnegative fee. Consequently the count \(N_5\)
in either row satisfies
\begin{equation}\label{eq:debit}
       N_5\ge |\mathcal A|-
        \frac{\sum_{p\in\mathcal A}\mathcal F(n)}{6-1/Y_0}.
\end{equation}
We choose \(D=.1499\) between the five-factor witness
\(.14971\) and the distribution limit \(3/20\). With \(Z,Y_0\) fixed below, the two
costs in \eqref{eq:cost} cross at a point of
\([.122176289,.122176290]\).
A fixed cut to its left gives rational integration limits.
We use
\[
  D=.1499,\qquad Z=.02353,\qquad Y_0=.31346,\qquad W=.12217 .
\]
Write \(B_0=\sS(c)M(X)/L\). The bounds in Section~\ref{sec:cert}
on the two constants in \eqref{eq:lower} and \eqref{eq:fee} give
\[
 \frac{2f(D/Z)}{\Klin Z}>23.86059,\qquad
 \frac{2}{\Klin Z}\int_Z^{Y_0}(1/t-1/Y_0)H_W(t)\dd t<66.98032 .
\]
For sufficiently large \(X\) we may therefore use \(23.8605 B_0\)
and \(66.981 B_0\) as lower and upper bounds for the two masses.
Inserting these bounds into \eqref{eq:debit} gives
\[
   \frac{N_5}{B_0}\ge
      \frac{47721}{2000}-\frac{66981/1000}{6-50000/15673}
           =\frac{487743}{22019000}>.022 .
\]
For the shift, \(1<p+a\le X\) omits at most \(O_a(1)\) endpoints
and ensures the very same logarithmic inequality. Its local class
is \(-a\) throughout. This proves Theorem~\ref{thm:even} and
Corollary~\ref{cor:shift}.

\section{A continuous threshold and its certificate}\label{sec:cert}

For a general \(k\) replace 6 in \eqref{eq:debit} by \(m=k+1\).
Using the better of the two marked-prime bounds in the model gives
a positive main term exactly when \(\mathcal R(D,Z,Y_0)<m\).
The coefficient in units \(B_0\) is then
\begin{equation}\label{eq:coeff}
     \frac{2f(D/Z)}{\Klin Z}\,
     \frac{m-\mathcal R(D,Z,Y_0)}{m-1/Y_0}.
\end{equation}
For each \(k\) a single interior point certifies the upper endpoint.
At the lower endpoint we eliminate \(Y_0\) by concavity before
subdividing the \(Z\)-interval.

\subsection{Eliminating the continuous marker cutoff}

For fixed \(Z\), \(f(D/Z)\) is nondecreasing in \(D\) and the
marked cost is nonincreasing. For fixed \(D\) the cost is nondecreasing
in \(Z\) on the common domain, by monotonicity of the linear sieve
functions. At a lower endpoint \(D\), for \(Z\le.003\) use
\(H_{D,Z}\ge1,\ f\le1,\ Y_0\le1/2\). Then
\[
 \mathcal R\ge 1/Y_0+\log(Y_0/Z)-1+Z/Y_0
       \ge 1+\log(.5/.003)>6 .
\]
The last inequality uses the decrease of this expression in \(Y_0\)
over the indicated range and its decrease in \(Z\).

Cover \([.003,D/2]\) by closed intervals \([l,h]\).
For the three lower endpoints \(h<1/m\). Set
\(r=\max(D,1/2-2l)\). Use an upper bound \(f_*\) for \(f(D/l)\)
and a lower envelope \(H_*\) for the cost at \(l\). The precise
envelopes are given below. For \(1/m\le y<r\) put
\[
    A(y)=\int_h^y H_*(t)\frac{\dd t}{t},\qquad
    B(y)=\int_h^y H_*(t)\dd t.
\]
Dropping \([Z,h]\) and enlarging the lower-sieve mass, a necessary
condition for success anywhere in the box is \(T(y)>0\) for some
\(y=Y_0\), where
\[
 T(y)=(m f_*-A(y))y+B(y)-f_*,
 \quad T'(y)=m f_*-A(y),\quad T''(y)=-H_*(y)/y .
\]
Here \(m y-1\ge0\). The envelopes satisfy \(H_*\ge\Klin_-/\Klin_+>2r\)
with the rational bounds on \(\Klin\) specified below. Thus
\(T''\le-2\) almost everywhere. If \(T'(1/m)\le0\), the strictly
negative integral contribution at \(1/m\) suffices. Otherwise, at
any interior test point \(y_*\),
\begin{equation}\label{eq:tangent}
          \sup T\le T(y_*)+\tfrac14|T'(y_*)|^2.
\end{equation}
This follows by maximizing the upper parabola obtained by integration.
Only the choice of \(y_*\) uses bisection. An error in locating a
stationary point cannot certify an invalid box.

\subsection{Evaluating the two integrals}

Let \(\Klin_-\le\Klin\le\Klin_+\) and \(s=D/l\). For \(s\le8\)
use the direct expression with \(\Klin_-\) in place of \(\Klin\)
and the same \(J_0\), taking the minimum with the ray bound.
Write \(K'=\Klin_-\), \(b_l=1/2-2l,\ c'=K'l\). In the range
\(t\le D-3l\) the direct expression is at most \(\Klin/3<2\),
whereas the other cost, if finite, is at least 2. Thereafter the
direct expression is \(c'/(D-t)\). For \(D<b_l\) the switch is at
\begin{equation}\label{eq:W}
               W(K')=(D-c'b_l)/(1-c').
\end{equation}
For \(D\ge b_l\) the direct cost is used up to \(D\).
The same description holds for the upper envelope using \(\Klin_+\)
and the exact \(J_0\). For \(s>8\) take \(f_*=1\) and replace the
direct expression in the lower envelope by
\(\max(1,c'/(D-t))\) on \(t<D\). This permits elementary integration
also at small \(l\). In this last case the very same surrogate is
bounded above and below for evaluating \eqref{eq:tangent}.

For the rational part \(c'/(D-t)\) the two integrals over \([v,w]\)
are
\[
      \frac{c'}D\log\frac{w(D-v)}{v(D-w)},\qquad
      c'\log\frac{D-v}{D-w}.
\]
The corresponding formulas on the ray part use \(1,b_l\) in place
of \(c',D\). For \(s\le8\), add to the direct rational part the
corrections
\begin{align*}
 &\frac{K'}s\int_3^{s-h/l}(J_0(u)-1)
                   \left(\frac1u+\frac1{s-u}\right)\dd u,\\
 &c'\int_3^{s-h/l}\frac{J_0(u)-1}{u}\dd u ,
\end{align*}
interpreting reversed limits as zero. The change of variable is
\(u=(D-t)/l\). At all evaluation points using these formulas
\(y\ge D-3l\) or \(h\ge D-3l\), checked in the certificate.
For the positive examples take \(h=l=Z\). The cost of the strategy
switching at \(W(\Klin_+)\) is bounded above by the upper envelope
and below by the lower envelope. Hence the upper bound for
\(A-B/y\) uses \(A\) from above and \(B\) from below.

\subsection{Rational error bounds}\label{sec:rounding}

Use fixed-point units of \(10^{-16}\). Reduce logarithms by powers of 2
to \([1,2]\), and use
\[
  2\sum_{j=0}^{19}\frac{v^{2j+1}}{2j+1},\qquad v=\frac{x-1}{x+1}.
\]
The remainder is at most \(2(1/3)^{41}/(41(1-1/9))<10^{-16}\).
Rounding \(v\) and each successive odd power down loses fewer than
three units per power, by the contraction \(v^2\le1/9\).
Allowing 200 units for the sum also covers the divisions.
Negative multiples of \(\log2\) use the opposite endpoint, and
\(-\log(1/x)\) gives the upper bound. For Euler's constant use
the harmonic sum to 1000 and consecutive Euler--Maclaurin bounds
ending with \(1/(12\cdot1000^2)\) and the additional
\(-1/(120\cdot1000^4)\). The exponential series through degree 20
with tail \(2/21!\) for \(0<\gamma<1\) yields
\(3.56214<\Klin_-\le\Klin\le\Klin_+<3.56215\).

Construct upper and lower tables for \(J_0,j_0\) up to 8 with step
\(h_0'=1/4096\). On open unit intervals both functions are at most
\(s\) for \(s\ge1\), with first and second derivatives of absolute
value at most 1. These bounds follow successively from the delay
equations, treating the constant initial pieces separately.
The second derivatives of \(J_0(u)/u,j_0(u)/u\) are bounded by 2:
on \([1,2]\) use the initial values, and for \(u\ge2\) use
\(1/u+4/u^2\le 3/2\). The trapezoidal increment therefore has
error at most \((h_0')^3/6\). The two endpoint divisions and averaging
lose at most two further units upwards when the computed average
is rounded down. Linear interpolation costs at most \((h_0')^2/8\).
All integer breakpoints are grid points.

For the correction integrals both denominators are at least 1.
The delay equations and Leibniz' rule give derivative bounds
\(i!\) for orders \(1\le i\le4\) on each open unit interval:
for a delayed argument \(v\ge2\) divide the product-rule bound
by \(i!\) and use
\((v/v^i+\sum_{j=1}^{i-1}v^{-(i-j)})/i\le1\);
for \(1\le v<2\) the numerator is constant.
Consequently a fourth derivative of either single correction kernel
is bounded by \(288=(8+4)4!\). Composite Simpson quadrature with
mesh \(1/64\), breaking at integers and using a final shorter
two-step panel, has error at most
\(288\,\mathrm{length}/(180\cdot64^4)\) per kernel. Its positive
weights preserve the ordinate bounds.

As a separate check of the two masses in Section~\ref{sec:five},
integrate the nonnegative integrand in \eqref{eq:fee} directly.
Split at \(W=.12217\) and all interior points \(D-jZ\) of the
direct piece. Divide each resulting interval of length \(a\) into
\(\lceil 2^{17}a\rceil\) equal subintervals. There are 38,005
subintervals. The direct cost and its first two derivatives are
bounded by \(4,8/Z,20/Z^2\), since the sieve argument is above 1.
On the ray part use \(8,64,1024\), since \(b-Y_0>1/8\).
As \(1/Z<43\), the second derivative of the whole integrand is
bounded in absolute value by \(60\cdot43^3\). On every interval of
length \(h'\) add \(60\cdot43^3(h')^3/24\) to the upper midpoint
sum. The resulting upper bound for the normalized marked mass is
\(66.980312535\), with normalized base mass at least \(23.860597552\).
The two integrations share the delay tables.

\subsection{Exhaustion of the boxes}

The following table records the strict signs. The last column counts
the accepted boxes at the lower endpoint. The upper bounds for
\(\mathcal R\) use the indicated \(Z,Y_0\) at the upper endpoint.
\begin{center}
\small
\begin{tabular}{@{}crrrrrr@{}}
\toprule
\(k\)& lower & upper & \(Z\)& \(Y_0\)& upper bound & boxes\\
\midrule
5 & .14970 & .14971 & .02353 & .31346 & 5.999955405 & 468\\
4 & .23846 & .23847 & .03856 & .31924 & 4.999924287 & 1020\\
3 & .353214& .35322 & .06898 & .34824 & 3.999961797 & 1197\\
\bottomrule
\end{tabular}
\end{center}
The subdivision starts with \([.003,D/2]\) and halves a box until
\(8h\le9l\) and the exclusion test succeeds. For \(s\le8\) use the
upper interpolation bound for \(f(D/l)\), capped at 1. If the
initial slope test fails, bisect the slope interval 15 times and
take the midpoint of the final interval as \(y_*\). In
\eqref{eq:tangent} use the lower bound for \(A\) and upper bound
for \(B\) in \(T\), and the larger absolute endpoint for \(T'\).
The upper-endpoint examples have strictly positive
margin, which persists on decreasing \(D\) slightly.

For strictness at the lower endpoints, include the boundary
\(Z=D/2\) by working with the margin
\[
 (my-1)f(D/Z)-\int_Z^y (y/t-1)H_{D,Z}(t)\dd t .
\]
At \(Z=D/2\) it is negative since \(Z<1/m\). Include also
\(y=\max(D,b)\) by a limit. On \(Z\ge.003\), extend the integrand
by zero above \(y\). Choosing the branch with the larger endpoint
bounds it uniformly in a neighbourhood of each lower \(D\), since
\(y-t\) cancels any simple pole. Thus dominated convergence gives
continuity also at the moving boundary. The box exclusions are
strict there by \eqref{eq:tangent} or the negative initial value
and nonpositive slope. Compactness leaves a negative margin for
slightly larger \(D\) as well. This proves Theorem~\ref{thm:crit}.

\appendix
\section{A high divisor block in Vaughan's identity}\label{sec:vaughan}

Consider the two Type I sums in \cite[(2.1)]{OGP}, with
\(b\le X^{.62204}\), divisor \(d=b\) and weight
\(\mu(b)\log(n/b)\), or \(d=bc'\), \(c'\le X^{.00004}\) and
weight \(\mu(b)\Lambda(c')\). Keep \(T<d\le2T\) with
\(X^{.5508}\le T\le X^{.62208}\). For the complete nonzero
frequency contribution \(I_q(T)\) in \eqref{eq:poisson} one obtains
\[
  \sqsum_{\substack{q\le X^{.15}\\(q,c)=1}}
       \tau(q)^C|I_q(T)|\ll_{C,J} XL^{-J}.
\]

Indeed write \(S_q'=Z_q'+I_q+E_q'\) for the original block, its old
zero mode and the nonprimitive correction, respectively. Use
\[
 I_q=(S_q'-S_r'/s)-(Z_q'-Z_r'/s)+I_r/s-(E_q'-E_r'/s).
\]
Section~\ref{sec:zero} treats the old zero difference. The small
nonzero terms together cost \(X^{.82604+O(\eps)}\) by the spacing
bound, and the corrections \(X^{.65+o(1)}\). For the discarded
moduli, use \(Z_q'\llog X/q\) and \eqref{eq:progression-moment} on their counting
function, whose first moment is \(O_J(XL^{-J})\) by Rankin's bound.
Fixed divisor weights are allowed here by expanding the gcd in the
second moment and using \(\tau(ab)\le\tau(a)\tau(b)\).

To compare \(S_q'\) and \(S_r'/s\), write \(n=uvtc'j\) with \(c'=1\)
in the first sum. Since \(b>X^{.55076}\), the second-order version
of \eqref{eq:hb} for \(\mu\) gives
\[
       \mu(b)=-\sum_{\substack{uvt=b\\u,v\le X^{.31102}}}
                       \mu(u)\mu(v).
\]
If either \(u\) or \(v\) reaches \(X^{.01}\), assign the first such
variable to the direction and apply Proposition~\ref{prop:bilin}.
To separate the conditions on \(b,bc',n\), box the five variables
at ratio \(1+L^{-A_0}\). At any product boundary \(j_0\) the number
of integers having a divisor within relative distance \(O(L^{-A_0})\)
of \(j_0\) is \(O(X(L^{-A_0}+1/j_0))\) by summing over those divisors.
Equation~\eqref{eq:progression-moment} and divisor moments absorb the boundary boxes.

\begin{samepage}
Otherwise \(t>X^{.529}\) is free, with \(n/t\le2X^{.471}\).
The boundary estimate permits inward smoothing. For each new divisor
apply Fourier inversion in \(n/X\) with a fixed outer cutoff.
The transform is bounded by a divisor power times
\(O_N(L^{O_N(1)}(1+|\xi|)^{-N})\), so that the polynomial derivative
losses of the common radial weight are integrable. Section~\ref{sec:typeone}
bounds the new nonzero terms by \(X^{.9605+O(\eps)}\) and compares
the new zero modes, completing the proof.
\par\end{samepage}

\begin{samepage}
\section*{Verification and acknowledgments}

I chose the broad direction of this research and understand the work
at that level. AI systems wrote the manuscript. Multiple AI agents
reviewed the arguments, and scripts checked selected numerical and
algebraic claims. I did not personally verify the technical mathematical
derivations. I take responsibility for this submission. The
\href{https://github.com/u5n/fi-primes-level-three-twentieths-p5/tree/v1.1.0}{accompanying files}
include a rational certificate for Section~\ref{sec:cert} and a
Lean~4 file covering nineteen statements on algebra, geometric
exponents and the finite sieve deduction. OpenAI Codex was used
for exploration, drafting and review.
\par\end{samepage}

\end{document}